\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,left=27mm,right=27mm,top=25mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage{booktabs,array,longtable,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Frobenius volumes, sharp restriction costs, and rigidity on surfaces},pdfauthor={Chunqing Liu and Chuyu Liu},pdfsubject={Paired Frobenius volumes, actual restriction maps, equality geometry; CC BY 4.0},pdfkeywords={Frobenius volume, common restriction cost, vector bundles, Harder--Narasimhan filtration, algebraic K-theory, Hodge standard conjecture, positive characteristic}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\cJ}{\mathfrak J}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ch}{\operatorname{ch}}

\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\coker}{coker}

\allowdisplaybreaks[2]
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.1em}
\setlist[itemize]{leftmargin=1.6em}
\title[Frobenius volumes and restriction costs]{Frobenius volumes, sharp restriction costs,\texorpdfstring{\\}{ }and rigidity on surfaces}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{4 January 2027}
\thanks{\copyright\ 2027 Chunqing Liu and Chuyu Liu. Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{document}
\begin{abstract}
Let $A$ be a globally generated vector bundle on a smooth projective
surface in positive characteristic and let $B$ be the dual kernel of
a generating presentation. Writing $v$ and $b$ for their quadratic
Frobenius section-growth coefficients and $s=c_1(A)^2$, we prove
$\sqrt{2v}+\sqrt{2b}\le\sqrt{s}$. Actual restriction cokernels on curves
define a common cost over finite smooth surface covers, lying between
$2b$ and $(\sqrt{s}-\sqrt{2v})^2$. When $\det A$ is ample, equality
is characterized by an exact sequence on the original surface with
two proportional ample or trivial line bundles. The absence of a
constant rank-one evaluation subspace gives an explicit strict gap.
A generated kernel cannot cancel a quotient's leading restriction
defect, whereas a defective kernel can disappear in an extension.
We compute restriction coefficients on products of a projective line
and a curve, with interlacing and actual pencil rigidity for negative
strong Harder--Narasimhan quotients. For presentations by curve bundles
or generated line sources we obtain affine defect laws and their
finite-cover transformation; the curve-source cost on a non-uniruled
surface has a sharp quarter bound. Two generated bundles with equal
rational Chow characters can have different defects on every fixed
ample testing curve and one can lie outside both source classes.
Moreover, equal integral Grothendieck classes on a fixed fourfold and
the same surface tester can have costs $0$ and $8n^2$. A sharp normal-jet
inequality has coefficient $6$ and gives volume certificates on
transverse determinantal surface testers. The opposite primitive
directions have a common leading volume density, and their exact
constant difference retains the prescribed primitive self-intersection.
The estimates do not determine the sign of this intersection.
\end{abstract}
\maketitle
\section{Introduction and main results}\label{sec:intro}

Restriction to a curve separates sections already present on a surface
from sections that appear only after restriction. For a generated bundle
in positive characteristic, both sides of this separation have useful
Frobenius asymptotics. Our main result bounds the two sides together and
identifies the geometry responsible for equality.

Throughout, $k$ is algebraically closed of characteristic $p>0$.
Varieties are integral and projective unless stated otherwise. For a
bundle $E$ on a smooth variety, put $E_q=F^{e*}E$, where $q=p^e$.
Frobenius is absolute; the associated scalar twists preserve all
dimensions below. On a smooth surface $T$ put
\[
 v_T(E)=\lim_{e\to\infty}q^{-2}h^0(T,E_q).
\]
This is the degree-zero cohomological Frobenius volume in the terminology
of Brenner \cite[Remark 2.12]{BrennerIrrational}. We include the elementary
existence and fixed-twist estimates needed in the paired restriction arguments.

Fix a generated bundle $A$ of rank $r>0$ and a generating presentation
\begin{equation}\label{eq:presentation}
 0\longrightarrow B^\vee\longrightarrow V\otimes_k\OO_T
 \longrightarrow A\longrightarrow0,\qquad \dim V=N.
\end{equation}
The generators need not be independent. Set
\begin{equation}\label{eq:main-data}
 L=\det A,\qquad s=L^2,\qquad v=v_T(A),\qquad b=v_T(B).
\end{equation}
We use additive notation for line bundles in intersection expressions.
The number $b$ depends only on $A$, since
\begin{equation}\label{eq:volume-character-intro}
 h^1(T,A_q)=bq^2+O(q),\qquad v-b=\deg_T\ch_2(A).
\end{equation}
In particular $b$ is a complementary volume, rather than an arbitrary
choice of an auxiliary bundle.

For a smooth integral ample curve $C\subset T$ define
\begin{align}
 k_q(A,C)&=\dim\coker\bigl[H^0(T,A_q)\longrightarrow
                      H^0(C,A_q|_C)\bigr],\label{eq:defect}\\
 \delta(A,C)&=\liminf_{e\to\infty}q^{-1}k_q(A,C),\nonumber\\
 \cJ_T(A)&=\inf_{\pi:T'\to T,\,C'}
       \frac{\delta(\pi^*A,C')^2}{\deg(\pi)(C')^2}.
       \label{eq:cost}
\end{align}
Here $\pi$ ranges over finite surjections from smooth projective integral
surfaces and $C'$ over smooth integral ample curves on $T'$. The identity
and inseparable covers are included. Each cover and curve is fixed
before the Frobenius liminf. We call \eqref{eq:cost} the common
restriction cost: a single cover and a single curve are used for the
whole bundle, including all of its specified summands. We do not assert
existence of a normalized defect limit on every surface.

\begin{theorem}[Paired volume and common cost]\label{thm:main}
With \eqref{eq:presentation}--\eqref{eq:cost},
\begin{equation}\label{eq:main-bound}
 \boxed{\sqrt{2v}+\sqrt{2b}\le\sqrt{s}},\qquad
 \boxed{2b\le\cJ_T(A)\le(\sqrt{s}-\sqrt{2v})^2}.
\end{equation}
The statements also hold with $A$ and $B$ interchanged. If $s=0$, both
volumes and both costs vanish. If $s>0$ and $f=\deg c_2(A)$, the volume
bound is equivalent to
\begin{equation}\label{eq:chern-bound}
 v\le\frac{(s-f)^2}{2s},\qquad b\le\frac{f^2}{2s}.
\end{equation}
For every fixed smooth integral ample $C\subset T$,
\begin{equation}\label{eq:fixed-curve-intro}
 \sqrt{2C^2b}\le\liminf_q\frac{k_q(A,C)}q
 \le\limsup_q\frac{k_q(A,C)}q
 \le L C-\sqrt{2C^2v}.
\end{equation}
\end{theorem}

The estimate for the image and the estimate for the cokernel concern
the same restriction map. Their sum has the known linear leading term
$qLC$. This is the source of the coupled bound. Applying the same
argument to each summand before optimizing also gives
\begin{equation}\label{eq:directsum-intro}
 \left(\sum_i\sqrt{2b_T(A_i)}\right)^2
 \le\cJ_T\left(\bigoplus_i A_i\right).
\end{equation}
The full direct-sum upper bound is recorded in
Corollary~\ref{cor:directsum}.

For a presentation \eqref{eq:presentation}, consider the condition
\begin{equation*}\tag{CP}\label{eq:CP}
 \text{there exists }W\subset V,\quad \dim W=N-r,
 \quad\rk(W\otimes\OO_T\longrightarrow A)\le1
 \text{ at every point.}
\end{equation*}
The subspace is constant over $k$; it is not a varying subspace of the
fibres of $V\otimes\OO_T$.

\begin{theorem}[Equality and quantitative rigidity]\label{thm:rigidity}
Assume $L$ is ample.
\begin{enumerate}
\item If \eqref{eq:CP} fails and $H$ is any very ample divisor, put
$\epsilon=(LH)^{-1}$. Then
\begin{equation}\label{eq:gap}
 \sqrt{2v/s}+\sqrt{2b/s}
 \le1-\bigl(1-\sqrt{1-\epsilon}\bigr)^2<1.
\end{equation}
\item If \eqref{eq:CP} holds, there is an exact sequence of bundles on
the original surface
\begin{equation}\label{eq:line-sequence}
 0\longrightarrow M^{-1}\longrightarrow P\oplus\OO_T^r
 \longrightarrow A\longrightarrow0,
 \qquad P+M=L,
\end{equation}
where $P,M$ are nef and generated away from finite subsets. Its volumes
are $v=P^2/2$ and $b=M^2/2$.
\item Equality in the volume inequality of Theorem~\ref{thm:main}
holds if and only if $A$ has a sequence \eqref{eq:line-sequence} in which
$P,M$ are each ample or trivial and are numerically nonnegative multiples
of $L$. Every generating presentation then satisfies \eqref{eq:CP}.
On this locus,
\begin{equation}\label{eq:equality-cost}
 \cJ_T(A)=M^2=2b,\qquad \cJ_T(B)=P^2=2v.
\end{equation}
\end{enumerate}
\end{theorem}

The strict gap is attached to the absence of \eqref{eq:CP}. It is not a
uniform gap for all bundles outside the equality locus: the line
bundles in \eqref{eq:line-sequence} can be nef and nonproportional.
The formula gives an explicit bound rather than an optimal gap constant.
All positive rational ratios $P:M$ occur on the equality locus, already
for a direct sum of an ample line and a dual evaluation kernel.

\subsection*{Further results and the structure of the paper}
Sections~\ref{sec:foundations} and \ref{sec:rigidity} prove the two main
theorems. Proposition~\ref{prop:quotient-defect} shows that a generated
kernel does not remove its quotient's leading defect, in contrast to
the reversed extension in Example~\ref{ex:extension-cancellation}.

Section~\ref{sec:ruled} calculates the defect for every generated
bundle on $\PP^1\times B$. The zero-slope section term is retained
because it contributes to the surface law. The negative normalized
Harder--Narasimhan slopes interlace, and equality forces an actual
single-line evaluation pencil after a common Frobenius pullback.
This part uses Langer's stabilization theorem \cite[Theorem 2.7]{Langer};
the two main theorems do not use stability.

For presentations by curve bundles or by generated line sources,
Section~\ref{sec:curve-sources} obtains an affine defect law with
intrinsic divisor and scalar offset, and computes its transformation
under finite covers. In the curve-source class on a non-uniruled surface
(a surface not dominated rationally by a product of a curve and
$\PP^1$, allowing inseparable maps), it proves the all-cover
bounds $D_A^2/4\le\cJ_T(A)\le D_A^2$, with an actual sharp example
for $p\ne2$. The bound gives positive cost even when $b_T(A)=0$.

Section~\ref{sec:k-theory} constructs an actual rational Chow character
separation on a product of a projective line and an elliptic curve:
the fixed-curve defects differ by one, and one bundle admits neither
of the two preceding source presentations. It also constructs pairs
with identical integral $K_0$ classes on $(\PP^1)^4$ and the same
primitive surface calibration, but costs $0$ and $8n^2$. The common
class is fixed within each pair and varies with $n$.

Section~\ref{sec:jets} proves the sharp normal-jet bound
\[
 v_T(E|_T)^2\ge6H^2v_X(E)
\]
for a surface in a fourfold whose normal bundle is generically
generated after twisting by $-H$. Section~\ref{sec:testers} uses rigidity
to exclude equality on sufficiently detecting surfaces for a nonzero
primitive fourfold class. It compares the leading volumes on actual
determinantal surfaces with generic complete intersections, and verifies
the positive normal direction directly from the kernel and cokernel
on each transverse rank drop. The opposite primitive directions have
the same leading density; the remaining constant difference is the
primitive square. The normal and finite-cover certificates express
additional conditions on these same actual objects.

\subsection*{Conventions and scope}
Numerical equivalence is denoted by $\equiv$. On a fourfold a fully
primitive codimension-two numerical class relative to $H$ satisfies
$\deg(zHD)=0$ for every divisor $D$. Degrees of intersections are
ordinary integers or rational numbers, never reduced modulo $p$.
The zero bundle has volume and cost zero. No Hodge or Tate conjecture
is assumed. The ordinary index theorem for divisor classes is used in
the rigidity and optimization arguments. Neither a universal sign for
primitive codimension-two intersections nor a geometric counterexample
to that sign is obtained.

\section{Frobenius growth and the two sides of restriction}
\label{sec:foundations}

\subsection{Growth, fixed twists, and finite maps}
The following estimates will also fix the meaning of all limits used
in the sequel. Standard cohomological and intersection-theoretic
inputs can be found in \cite{Hartshorne,Fulton,Stacks}.

\begin{proposition}\label{prop:growth}
For a vector bundle $E$ on a smooth projective surface,
\[
 h^0(T,E_q)=v_T(E)q^2+O(q).
\]
For every fixed torsion-free coherent sheaf $W$ of rank $t$,
\begin{equation}\label{eq:fixed-sheaf}
 h^0(T,E_q\otimes W)=t\,h^0(T,E_q)+O(q).
\end{equation}
If $\pi:T'\to T$ is proper, dominant, and generically finite between
smooth projective surfaces, then
\begin{equation}\label{eq:cover-volume}
 v_{T'}(\pi^*E)=\deg(\pi)v_T(E).
\end{equation}
The degree includes its inseparable factor.
\end{proposition}

\begin{proof}
Choose a smooth very ample divisor $H$. Dual generation gives a
subbundle inclusion $E\hookrightarrow\OO_T(aH)^M$ for some $a\ge0$.
After Frobenius pullback and restriction to $H$,
\[
 h^0(H,E_q(jH)|_H)\le M\max\{0,(aq+j)H^2+1\}.
\]
Here a line of degree $d$ on a smooth integral curve has at most
$\max\{0,d+1\}$ sections. Successive restriction yields, for every
integer $j$,
\begin{equation}\label{eq:twist-error}
 |h^0(E_q(jH))-h^0(E_q)|
 \le M|j|\bigl((aq+|j|)H^2+1\bigr).
\end{equation}
For fixed $W$, choose generically invertible injections
\[
 \OO_T(-mH)^t\hookrightarrow W\hookrightarrow\OO_T(mH)^t.
\]
They are obtained from generically independent sections of sufficiently
positive twists of $W$ and its dual; torsion-freeness removes their
kernels. Tensoring by $E_q$ and using \eqref{eq:twist-error} proves
\eqref{eq:fixed-sheaf}.

Absolute Frobenius is finite flat of degree $p^2$ on the smooth surface
(for flatness see \cite[Tag 0EC0]{Stacks}).
The projection formula and \eqref{eq:fixed-sheaf}, with
$W=F_*\OO_T$, give
\[
 |h^0(E_{pq})-p^2h^0(E_q)|\le Kq.
\]
Consequently the successive differences of $q^{-2}h^0(E_q)$ are
bounded by $K/(p^2q)$. The geometric tail converges and gives
\begin{equation}\label{eq:tail-error}
 \left|v_T(E)-q^{-2}h^0(E_q)\right|
 \le\frac{K}{p(p-1)q}.
\end{equation}
Scalar twisting by Frobenius preserves dimensions because $k$ is
perfect. Finally $\pi_*\OO_{T'}$ is torsion-free of rank $\deg\pi$.
Apply the projection formula on $H^0$, the commutation of Frobenius
with $\pi$, and \eqref{eq:fixed-sheaf}. No assertion about higher direct
images is required.
\end{proof}

\begin{proposition}\label{prop:complementary}
For \eqref{eq:presentation}, $b=v_T(B)$ is independent of the
presentation and satisfies \eqref{eq:volume-character-intro}. Moreover,
\[
 b_T(B)=v_T(A),\qquad
 b_{T'}(\pi^*A)=\deg(\pi)b_T(A)
\]
for the maps in Proposition~\ref{prop:growth}.
\end{proposition}

\begin{proof}
All pullbacks of \eqref{eq:presentation} are exact, since the sequence
is locally split. Its cohomology and Serre duality give
\[
 h^1(A_q)=h^2(B_q^\vee)+O(1)
        =h^0(B_q\otimes\omega_T)+O(1)=bq^2+O(q).
\]
The first error is bounded using only the fixed cohomology of
$V\otimes\OO_T$. Also $A_q^\vee\hookrightarrow\OO_T^N$, so
$h^2(A_q)\le N h^0(\omega_T)$. Riemann--Roch reads
\[
 \chi(A_q)=q^2\deg\ch_2(A)-\frac q2 c_1(A)K_T
                   +r\chi(\OO_T).
\]
Comparing quadratic coefficients proves the claims. Dualizing the
presentation interchanges $A$ and $B$; pulling it back and applying
\eqref{eq:cover-volume} proves the scaling of $b$.
\end{proof}

\subsection{One section estimate for an image and its adjoint}

\begin{lemma}[Section multiplication]\label{lem:product}
Let $C$ be an integral projective curve, let $R$ be a nonzero subspace
of sections of a line bundle, and let $U$ be a nonzero subspace of
sections of a vector bundle. Then multiplication has image of
dimension at least $\dim R+\dim U-1$.
\end{lemma}

\begin{proof}
The kernel of $R\otimes U$ contains no nonzero pure tensor, by
integrality. Its projectivization is disjoint from the Segre variety
$\PP(R)\times\PP(U)$. The projective dimension theorem gives the
claimed bound. The conclusion is immediate if the kernel is zero.
\end{proof}

\begin{lemma}[Actual restriction image]\label{lem:image}
Let $C\subset T$ be smooth, integral and ample, with $c=C^2$.
For a fixed vector bundle $E$ and fixed line bundle $D$, let $i_q$ be
the image dimension of the restriction of $W_q=E_q\otimes D$ to $C$.
Then
\begin{equation}\label{eq:image-square}
 h^0(T,W_q)\le\frac{i_q^2}{2c}+O(q),\qquad
 \liminf_q i_q/q\ge\sqrt{2c\,v_T(E)}.
\end{equation}
No moving-system hypothesis on $|C|$ is needed.
\end{lemma}

\begin{proof}
Set $f_j=h^0(W_q(-jC))$ and $l_j=f_j-f_{j+1}$ for $j\ge0$.
Each $l_j$ is an actual image dimension on $C$, $l_0=i_q$, and
$f_0=\sum_{j\ge0}l_j$ because $f_j$ eventually vanishes. For all
$j\ge J$, with $J$ fixed, Serre vanishing makes restriction of
$H^0(\OO_T(jC))$ to $C$ surjective. Its dimension is
$jc+1-g(C)>0$. Lemma~\ref{lem:product}, applied to sections that lift
to $T$, gives
\[
 l_j\le(l_0+g(C)-jc)_+\quad(j\ge J).
\]
The finitely many $l_j$ with $j<J$ are $O(q)$, as is $l_0$: use a fixed
subbundle embedding of $E$ into positive lines, pull it back, and
restrict to $C$. Summing the arithmetic progression gives
\[
 f_0\le O(q)+\sum_{j\ge0}(l_0+g(C)-jc)_+
       =\frac{l_0^2}{2c}+O(q).
\]
The last assertion follows from Proposition~\ref{prop:growth} and its
fixed-twist comparison.
\end{proof}

\begin{lemma}[Adjoint image of the same cokernel]\label{lem:adjoint}
For a fixed $C$ as above,
\begin{equation}\label{eq:adjoint-image}
 k_q(A,C)=h^0(B_q\otimes\omega_T(C))
                -h^0(B_q\otimes\omega_T)+O(1).
\end{equation}
In particular,
\begin{equation}\label{eq:cokernel-lower}
 \liminf_q k_q(A,C)/q\ge\sqrt{2C^2b}.
\end{equation}
\end{lemma}

\begin{proof}
Twisting the presentation by $-C$ and using duality gives
\[
 h^1(A_q(-C))=h^0(B_q\otimes\omega_T(C))+O(1).
\]
The untwisted version gives the analogous formula for $h^1(A_q)$.
The actual cokernel of restriction is the kernel of
$H^1(A_q(-C))\to H^1(A_q)$. The cokernel of this latter map has
dimension at most $h^1(C,A_q|_C)\le Ng(C)$, since $A_q|_C$ is a
quotient of $\OO_C^N$. This proves \eqref{eq:adjoint-image}.
Its right side, without the bounded error, is the actual image
dimension for $B_q\otimes\omega_T(C)$ restricted to $C$. Apply
Lemma~\ref{lem:image}.
\end{proof}

\subsection{Proof of the sharp inequalities}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $a_q$ be the image dimension for $A_q$ restricted to a fixed $C$.
Generation and curve Riemann--Roch give
\begin{equation}\label{eq:same-map}
 a_q+k_q(A,C)=h^0(C,A_q|_C)=qLC+O(1).
\end{equation}
The two preceding lemmas yield
\[
 \liminf_q a_q/q\ge\sqrt{2C^2v},\qquad
 \liminf_q k_q/q\ge\sqrt{2C^2b}.
\]
Together with \eqref{eq:same-map}, they prove
\eqref{eq:fixed-curve-intro} and
\begin{equation}\label{eq:fixed-curve-pair}
 \sqrt{2C^2v}+\sqrt{2C^2b}\le LC.
\end{equation}
Apply \eqref{eq:cokernel-lower} on each fixed cover and use
Proposition~\ref{prop:complementary}; every term in \eqref{eq:cost}
is at least $2b$.

For the upper bounds use only the identity cover. Fix very ample $H$.
The determinant $L$ is generated, so $mL+H$ is very ample for every
$m\ge0$. For a smooth integral $C_m$ in this class,
\begin{equation}\label{eq:curve-limit}
 \frac{LC_m}{\sqrt{C_m^2}}
 =\frac{ms+LH}{\sqrt{m^2s+2mLH+H^2}}\longrightarrow\sqrt{s}.
\end{equation}
If $s=0<LH$, this ratio tends to zero; if $s=LH=0$, it is identically
zero. Take the Frobenius limits for each fixed $m$, then let $m$ tend
to infinity in \eqref{eq:fixed-curve-pair} and
\eqref{eq:fixed-curve-intro}. This proves \eqref{eq:main-bound} and
the $s=0$ assertion. It does not assert that a zero infimum is attained.

The dual presentation proves the assertions for $B$. If $B=0$, then
$A\simeq\OO_T^N$, and all the statements follow directly from the
zero-bundle convention.

Finally $c_2(B)$ has degree $s-f$. Both $f$ and $s-f$ are nonnegative:
for a generated bundle the second Chern number is represented by the
effective degeneracy locus of general sections, or is zero in rank
less than two. Put $x=\sqrt{2v/s}$, $y=\sqrt{2b/s}$ and $u=f/s$.
Then $x^2-y^2=1-2u$, with $0\le u\le1$. The inequality $x+y\le1$
implies $x\le1-u$ and $y\le u$, and these two inequalities imply
$x+y\le1$. Squaring gives \eqref{eq:chern-bound}.
\end{proof}

\begin{corollary}[Specified direct sums]\label{cor:directsum}
Let $A=\bigoplus_{i=1}^m A_i$ with each $A_i$ generated, and put
$v_i=v_T(A_i)$, $b_i=b_T(A_i)$ and $s=c_1(A)^2$. Then
\begin{align}
 \sum_i\sqrt{2v_i}+\sum_i\sqrt{2b_i}&\le\sqrt{s},\label{eq:sum-volumes}\\
 \left(\sum_i\sqrt{2b_i}\right)^2
 &\le\cJ_T(A)
 \le\left(\sqrt{s}-\sum_i\sqrt{2v_i}\right)^2.
 \label{eq:sum-costs}
\end{align}
\end{corollary}

\begin{proof}
Image and cokernel dimensions add exactly on the same curve at every
$q$. Apply their individual lower bounds, use that the liminf of a
finite sum is at least the sum of the liminfs, and repeat the two
optimizations above. No infimum is interchanged with a sum.
\end{proof}

\begin{example}[All positive rational equality ratios]\label{ex:ratios}
Take a very ample $H$ and positive integers $a,d$. Put $P=aH$, $M=dH$,
and choose a generating system of $M$ with dual kernel $D(M)$:
\[
 0\longrightarrow M^{-1}\longrightarrow\OO_T^n
 \longrightarrow D(M)\longrightarrow0.
\]
For $A=P\oplus D(M)$, Serre duality and vanishing give
$v_T(A)=P^2/2$ and $b_T(A)=M^2/2$. Since $P,M$ are proportional,
the paired inequality is equality and the two cost bounds coincide
at $M^2$. This proves sharpness with both volumes positive, on every
smooth projective surface. The endpoints are supplied by an ample
line and its dual evaluation kernel.
\end{example}

\subsection{Restriction through an extension}
The order of an extension matters for the common restriction cost.

\begin{proposition}[Persistence of a quotient defect]\label{prop:quotient-defect}
Let $0\to K\to E\to A\to0$ be an exact sequence of bundles on $T$.
For every fixed smooth integral ample $C$ such that $K|_C$ is
generated, and for every $q=p^e$,
\begin{equation}\label{eq:quotient-defect}
 k_q(E,C)\ge k_q(A,C)-\rk(K)g(C).
\end{equation}
Consequently $\delta(E,C)\ge\delta(A,C)$. If $A$ is generated on $T$,
regardless of generation of $E$, one obtains the fixed-curve bound
\begin{equation}\label{eq:quotient-sign-gap}
 \delta(E,C)\ge\sqrt{\max\{0,-2C^2\deg_T\ch_2(A)\}}.
\end{equation}
In particular zero defect on this curve implies $\deg_T\ch_2(A)\ge0$.
If $K$ is generated on $T$,
the same inequality holds on every fixed admissible cover and curve.
If $E$ is also generated, then so is $A$ and $\cJ_T(E)\ge\cJ_T(A)$.
In this case a zero cost for $E$ implies $\deg_T\ch_2(A)\ge0$.
\end{proposition}
\begin{proof}
Frobenius pullback preserves the exact sequence. The map from the
restriction cokernel of $E_q$ to that of $A_q$ has cokernel which is
a quotient of
\[
 H^0(C,A_q|_C)/\im H^0(C,E_q|_C).
\]
The latter injects into $H^1(C,K_q|_C)$. Because $K_q|_C$ is generated,
$\rk K$ generically independent sections give an injection from a
trivial bundle of this rank with torsion cokernel on $C$. Its $H^1$
surjects onto $H^1(C,K_q|_C)$, giving the upper bound
$\rk(K)g(C)$. This proves \eqref{eq:quotient-defect}. Divide by $q$
before optimizing any cover or curve. If $K$ is generated on $T$,
its pullback is generated on every allowed cover; when $E$ is generated,
this gives the cost inequality. When $A$ is generated,
\eqref{eq:fixed-curve-intro} and $b_T(A)=v_T(A)-\deg_T\ch_2(A)$
give \eqref{eq:quotient-sign-gap}. Finally Theorem~\ref{thm:main} gives $2b_T(A)\le
\cJ_T(A)$ and Proposition~\ref{prop:complementary} gives
$\deg_T\ch_2(A)=v_T(A)-b_T(A)$, so zero cost implies the claimed sign.
\end{proof}

Under the stronger hypotheses that $H^1(T,K_q)=H^1(C,K_q|_C)=0$
and the restriction of sections of $K_q$ is surjective, the short
exact sequences of section spaces and the snake lemma instead give
$k_q(E,C)=k_q(A,C)$ at that stage. In particular this equality holds
eventually when $K$ is a direct sum of ample lines.
It need not hold when the defective bundle is the kernel rather
than the quotient.

\begin{example}[Cancellation in the opposite order]\label{ex:extension-cancellation}
Choose an ample generated line $D$ and three sections with no common
zero on $T$. Their dual evaluation sequence and its Koszul sequence
give actual exact sequences
\begin{equation}\label{eq:extension-cancellation}
 0\to\OO_T(-D)\to\OO_T^3\to Q\to0,
 \qquad
 0\to Q\to\OO_T(D)^3\to\OO_T(2D)\to0.
\end{equation}
For every fixed smooth integral ample $C$,
$k_q(Q,C)=qDC+O_C(1)$ by duality, curve Riemann--Roch and Serre
vanishing, exactly as for the ample-source block computed in
\eqref{eq:Euler-defect}. The other two bundles in the second
sequence have zero defect for large $q$ by Serre vanishing. In fact
$\cJ_T(Q)=D^2$, since $v_T(Q)=0$, $b_T(Q)=D^2/2$ and the main
two-sided bound is then an equality. The two positive middle and
quotient terms have cost zero. Thus the cost is not additive under
extensions; the order of the sequence is essential.
Here $\deg\ch_2(Q)=-D^2/2$ but $\deg\ch_2(\OO_T(D)^3)=3D^2/2$;
the cancellation does not preserve this second character.
\end{example}

\section{Constant subspaces and equality geometry}\label{sec:rigidity}
Assume $L=\det A$ is ample. Put $x=\sqrt{2v/s}$ and $y=\sqrt{2b/s}$.
Thus $x+y\le1$, $s>0$, and $B$ has positive rank.

\subsection{Effective thresholds}
Define
\begin{equation}\label{eq:thresholds}
 \tau_A=\sup\{t/q:t\in\Z_{\ge0},\ H^0(A_q(-tL))\ne0\},
\end{equation}
and define $\tau_B$ similarly. Both lie in $[0,1]$. Indeed
$\OO(tL)\hookrightarrow A_q$ has a quotient with effective first
Chern class: its torsion-free part is generated and its divisorial
torsion is effective. Intersecting $(q-t)L$ with $L$ gives $t\le q$.
Any two chosen ratios can be realized at a common Frobenius power.

\begin{lemma}\label{lem:threshold-lower}
One has
\begin{align}
 \tau_A&\ge1-y-\sqrt{(1-y)^2-x^2},\label{eq:tauA}\\
 \tau_B&\ge1-x-\sqrt{(1-x)^2-y^2}.\label{eq:tauB}
\end{align}
\end{lemma}
\begin{proof}
Choose smooth very ample $C\in|aL|$, and set
$l_j=h^0(A_q(-jC))-h^0(A_q(-(j+1)C))$. Section multiplication gives
$l_j\le(l_0+K-ja^2s)_+$ for all $j\ge0$, with fixed $K$.
Also $l_j=0$ if $j>\tau_Aq/a$, while
$\limsup l_0/q\le as(1-y)$ by the same-map estimates. Dividing the
sum by $q^2$ and using the mesh $w=aj/q$ gives
\begin{equation}\label{eq:truncated-integrals}
 x^2\le2\int_0^{\tau_A}(1-y-w)_+\,dw,
 \qquad y^2\le2\int_0^{\tau_B}(1-x-w)_+\,dw.
\end{equation}
The second inequality uses the dual presentation. Solve the quadratic
inequalities below their breakpoints; above them the bounds are automatic.
\end{proof}
\subsection{Independence over Frobenius powers}
\begin{lemma}\label{lem:independence}
If $H$ is very ample, $m\ge0$ and $mLH<q$, independent $k$-sections
of $mL$, in one rational trivialization, are independent over $k(T)^q$.
\end{lemma}
\begin{proof}
Choose smooth $C_0\in|H|$ and $a_0\in C_0$. For the rank-two flag
valuation at $(C_0,a_0)$, the first order $j$ of a section satisfies
$0\le j\le mLH/H^2<q$. After dividing by the equation of $C_0$ to
order $j$, its restriction has order at $a_0$ between zero and
$(mL-jH)H\le mLH<q$. One-dimensional valuation leaves allow
leading-coefficient elimination to give a basis with distinct pairs.
A rational trivialization shifts all pairs equally. Their residues
modulo $q\Z^2$ remain distinct. Multiplying by a nonzero $q$th power
shifts a valuation by $q\Z^2$, so any relation would have a unique
smallest valuation and could not vanish.
\end{proof}

\begin{corollary}\label{cor:no-small-relations}
For independent sections $w_i$ of a vector bundle, a relation
$\sum_i a_iF^{e*}w_i=0$ with $a_i\in H^0(mL)$ and $mLH<q$ is zero.
\end{corollary}
\begin{proof}
Expand the coefficients in a basis of their span and use rational
frames. The lemma forces each constant relation among pulled-back
sections to vanish. Taking $q$th roots of constants gives a relation
among the original independent sections.
\end{proof}

\subsection{Two sections and a Pl\"ucker vector}
\begin{proposition}\label{prop:threshold-upper}
If \eqref{eq:CP} fails, then
\begin{equation}\label{eq:tau-sum}
 \tau_A+\tau_B\le1-(LH)^{-1}
\end{equation}
for every very ample $H$.
\end{proposition}
\begin{proof}
Put $k_0=N-r\ge2$. Choose simultaneous injections
$P_0=\OO(tL)\hookrightarrow A_q$ and $M_0=\OO(uL)\hookrightarrow B_q$.
If $t+u=0$ the bound is automatic. Otherwise a sufficiently high
further Frobenius power ensures $H^1(-(t+u)L)=0$ by duality and
Serre vanishing, preserving both ratios.

The preimage $K$ of $P_0$ in $V^{(q)}\otimes\OO_T$ is locally free,
with $0\to B_q^\vee\to K\to P_0\to0$. The map $M_0\to B_q$ lifts
to $K^\vee$, since its obstruction is in $H^1(-(t+u)L)$. The dual
map $K\to M_0^\vee$ is generically surjective, with image
$M_0^\vee(-D)\otimes I_Z$, where $D$ is effective and $Z$ finite.
Its kernel $W'$ has rank $k_0$ and determinant
$\OO(-(q-t-u)L+D)$.

Inclusion in the trivial bundle gives a nonzero Pl\"ucker vector,
extended across finitely many points by normality. Multiplying by
the equation of $D$ gives coefficients in $H^0(mL)$, where
$m=q-t-u\ge0$; the nonnegativity follows by intersecting an effective
coefficient class with $L$. Generically its plane maps to rank at most
one in $A_q$. Contract the vector with every constant
$(k_0-2)$-covector, and project to
$U^{(q)}$, where $U=\im[\bigwedge^2V\to H^0(\bigwedge^2A)]$.
Each projection is a relation among the Frobenius pullbacks of a basis
of $U$, with coefficients in $H^0(mL)$.

If $mLH<q$, Corollary~\ref{cor:no-small-relations} makes all these
projected contractions zero. Specialize the nonzero decomposable
vector at a $k$-point of its dense open domain. Its contractions span
the exterior square of that fixed plane, so this square lies in the
constant kernel of $\bigwedge^2V^{(q)}\to U^{(q)}$. Untwisting
constants gives \eqref{eq:CP}, a contradiction. Hence
$(q-t-u)LH\ge q$. Taking suprema over ratios at common powers proves
the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigidity}(i)]
Put $d=1-x-y$ and $\epsilon=(LH)^{-1}$. The threshold bounds give
\[
 \epsilon\le\sqrt d\bigl(\sqrt{1+x-y}+\sqrt{1-x+y}\bigr)-d
 \le2\sqrt d-d.
\]
For $d\in[0,1]$ and $\epsilon\in(0,1]$ this implies
$d\ge(1-\sqrt{1-\epsilon})^2$.
\end{proof}

\subsection{The sequence on the original surface}
\begin{proposition}\label{prop:constant-geometry}
Condition \eqref{eq:CP} gives \eqref{eq:line-sequence}, with $P,M$ nef
and generated away from finite subsets.
\end{proposition}
\begin{proof}
The classifying map to the Grassmannian is finite onto its image,
since its Pl\"ucker pullback $L$ is ample. A positive-dimensional
projective fibre would contain a curve of $L$-degree zero. The
rank-zero locus of $W$ is the inverse image of the single point whose
kernel is $W$, and is finite. The generic rank is one; rank zero
everywhere would make $A$ a quotient of a trivial bundle of the same
rank and force $L$ to be trivial.

Saturate the rank-one image to $P\subset A$. The depth lemma makes
$P$ reflexive, hence a line bundle on the smooth surface. A complement
$V_1$ to $W$, of dimension $r$, generates $A/P$. Thus
$P\oplus(V_1\otimes\OO_T)\to A$ is surjective, with line kernel
$M^{-1}$ and $P+M=L$. The line $P$ is generated off the finite
rank-zero locus. Maximal wedges of the generators of $A/P$ generate
$M=\det(A/P)$ off its finite nonfree locus. Both lines have a section
nonzero at the generic point of every given curve, and are nef.
\end{proof}

\begin{lemma}\label{lem:nef-volume}
For a nef line $R$,
\[
 h^0(qR)=\tfrac12R^2q^2+o(q^2),\qquad h^1(-qR)=o(q^2).
\]
Consequently \eqref{eq:line-sequence} gives $v=P^2/2$ and $b=M^2/2$.
\end{lemma}
\begin{proof}
For numerically nonzero $R$, $K_T-qR$ eventually has negative degree
against an ample divisor; Riemann--Roch gives the lower bound. For
numerically trivial $R$ the lower bound zero suffices. Fix effective
very ample $H$. At fixed $a$ and $q$ divisible by $p^a$, inclusion
into $q(R+p^{-a}H)$ gives the ample upper coefficient
$(R+p^{-a}H)^2/2$. Let $a$ tend to infinity. Fixed canonical twists
have the same coefficient by Proposition~\ref{prop:growth}. Duality,
Riemann--Roch and bounded $h^0(-qR)$ give the second formula.
Pull back \eqref{eq:line-sequence} by Frobenius. Its kernel and the
kernel's $H^1$ do not change the quadratic term in $H^0$, so $v=P^2/2$.
Now $\ch_2(A)=(P^2-M^2)/2$ gives $b=M^2/2$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:rigidity}]
Part (ii) follows. Equality forces \eqref{eq:CP} for every presentation
by part (i). The resulting sequence satisfies the divisor-index bounds
\[
 LP\ge\sqrt{L^2P^2},\qquad LM\ge\sqrt{L^2M^2}.
\]
Since $P+M=L$, equality in the paired bound forces equality in both.
The index equality criterion makes $P,M$ nonnegative numerical
multiples of $L$. A positive multiple is ample by the numerical
criterion; a numerically trivial line with a nonzero section is
trivial. Both constructed lines have sections. Conversely any
sequence in part (iii) has these volumes and gives equality. The
lower and upper cost bounds then coincide, proving
\eqref{eq:equality-cost} for every evaluation kernel.
\end{proof}

\begin{remark}\label{rem:equality-defect}
On each fixed allowed cover and fixed smooth ample curve, the equality
sequence also gives $k_q(A,C)=qMC+O_C(1)$ by Serre vanishing and
duality. The trivial summands restrict isomorphically on $H^0$;
their possibly nonzero higher cohomology stays bounded. A smooth high multiple of
$M$ on the identity cover attains the cost if $M$ is ample. If $M$ is
trivial, every fixed normalized defect is zero.
\end{remark}

\section{Exact restriction laws on a product ruled surface}\label{sec:ruled}
Let $B_0$ be a smooth projective curve of genus $g$, and let
$f:T=\PP^1\times B_0\to B_0$. Write $S$ for the pullback of the
hyperplane class of $\PP^1$ and $F$ for a fibre of $f$. Then
$S^2=F^2=0$ and $SF=1$. Fix a generated bundle $A$ of rank $r$, with
$c_1(A)=aS+b_0F$, and put $E_j=f_*A(-jS)$ for $j=0,1,2$.
These direct images are torsion-free on $B_0$ and hence locally free.
The fibre splitting of $A$ has nonnegative degrees. Thus
$R^1f_*A=R^1f_*A(-S)=0$, and
\begin{equation}\label{eq:relative-ranks}
 \rk E_0=a+r,\quad\rk E_1=a,\quad
 0\longrightarrow E_1\longrightarrow E_0\longrightarrow A_x
 \longrightarrow0
\end{equation}
for every $x\in\PP^1$, where $A_x=A|_{\{x\}\times B_0}$.
The relative diagonal resolution of $\PP^1$ gives
\begin{equation}\label{eq:relative-eval}
 0\longrightarrow\OO_T(-S)\otimes f^*E_1
 \longrightarrow f^*E_0\longrightarrow A\longrightarrow0.
\end{equation}
In particular
\begin{equation}\label{eq:ruled-character}
 \deg\ch_2(A)=\deg E_1,\qquad \deg E_0-\deg E_1=b_0.
\end{equation}

\subsection{Strong slopes and the constant term}
By Langer's theorem \cite[Theorem 2.7]{Langer}, some Frobenius
pullback of each $E_j$ has strongly semistable Harder--Narasimhan
quotients. Divide their slopes by that Frobenius degree and denote the
normalized slopes and ranks of any curve bundle $E$ by $\lambda_i,r_i$.
Set
\[
 \gamma(E)=\sum_{\lambda_i>0}r_i\lambda_i,\qquad
 \beta(E)=\sum_{\lambda_i<0}(-r_i\lambda_i),
\]
and let $r_+(E),r_-(E)$ be the total ranks of the positive and negative
parts. Thus $\gamma(E)-\beta(E)=\deg E$.
For the zero-slope quotient $W$ at a stabilized stage, put
$\tau(E)=\lim_n h^0(F^{n*}W)$, with value zero if it is absent.

\begin{lemma}\label{lem:curve-constant}
The last limit is an eventual integer with $0\le\tau(E)\le\rk W$.
For each fixed line $R$ of positive degree $v_0$ and all sufficiently
large $q$,
\begin{align}
 h^0(E_q)&=q\gamma(E)+r_+(E)(1-g)+\tau(E),\label{eq:curve-h0}\\
 h^0(E_q\otimes R^{-1})
 &=q\gamma(E)+r_+(E)(1-g-v_0).\label{eq:curve-negative}
\end{align}
\end{lemma}
\begin{proof}
Frobenius gives semilinear injections of sections of $W$. A semistable
degree-zero bundle has at most its rank in sections, since evaluation
at a point is injective. Hence the integer sequence stabilizes.
After further Frobenius pullback, the positive part, also after the
fixed negative twist, has minimum slope greater than $2g-2$ and no
$H^1$. Negative parts have no sections. The zero part contributes
$\tau(E)$ without the twist and no sections after it. Riemann--Roch
and the vanishing of $H^1$ of the positive part give both identities,
including in the presence of extensions.
\end{proof}

Write $\gamma_j=\gamma(E_j)$ and $\beta_j=\beta(E_j)$, and define
\begin{equation}\label{eq:ruled-coefficients}
 \begin{gathered}
 \alpha=a-r_+(E_1),\quad \tau=\tau(E_1),\quad
 \kappa=\beta_1-\beta_0=b_0+\gamma_1-\gamma_0,\\
 \eta=b_0-\gamma_1+\gamma_2,\qquad
 c=\gamma_0-2\gamma_1+\gamma_2+\tau=\eta-\kappa+\tau.
 \end{gathered}
\end{equation}
Then $\kappa\ge0$: Frobenius pullback of \eqref{eq:relative-ranks}
and bounded $H^1$ of the generated $A_x$ give $\beta_1\ge\beta_0$.
Also $0\le\tau\le\alpha$.

\begin{theorem}[Exact affine restriction law]\label{thm:ruled-law}
For every smooth integral ample curve $C$ with
$\OO_T(C)=\OO_{\PP^1}(u)\boxtimes R$, where $u>0$ and
$v_0=\deg R>0$, the normalized defect is a limit and
\begin{equation}\label{eq:ruled-defect}
 k_q(A,C)=q(\alpha v_0+\eta u-c)+O_C(1).
\end{equation}
Moreover,
\begin{equation}\label{eq:ruled-volumes}
 v_T(A)=\gamma_1,\qquad b_T(A)=\beta_1,
\end{equation}
and
\begin{equation}\label{eq:ruled-nonnegative}
 \eta\ge\kappa\ge0,\quad
 \delta(A,C)=(u-1)\eta+(v_0-1)\alpha+(\alpha-\tau)+\kappa.
\end{equation}
\end{theorem}
\begin{proof}
Relative Frobenius on $\PP^1$ satisfies
\[
 F_*^e\OO=\OO\oplus\OO(-1)^{q-1},\qquad
 F_*^e\OO(-u)=\OO(-1)^{q-u+1}\oplus\OO(-2)^{u-1}
\]
for $q>u$. Splitting and the section dimensions after every integral
twist prove these formulas. Projection formula and flat base change
for Frobenius of $B_0$ give exactly
\begin{align*}
 h^0(T,A_q)&=h^0((E_0)_q)+(q-1)h^0((E_1)_q),\\
 h^0(T,A_q(-C))&=(q-u+1)h^0((E_1)_q\otimes R^{-1})
 +(u-1)h^0((E_2)_q\otimes R^{-1}).
\end{align*}
Field twists in this factorization of absolute Frobenius preserve
dimensions. Insert Lemma~\ref{lem:curve-constant}. The coefficient of
$q$ in the difference is
\[
 \gamma_0+(u-2)\gamma_1-(u-1)\gamma_2
                  +v_0r_+(E_1)+\tau.
\]
The curve bundle is generated, so its $H^0$ is
$q(av_0+b_0u)+O_C(1)$. Subtraction proves
\eqref{eq:ruled-defect}. The quadratic coefficient of the first
identity is $\gamma_1$; \eqref{eq:ruled-character} gives the formula
for $b_T(A)$.

For $\eta-\kappa=\gamma_0-2\gamma_1+\gamma_2\ge0$, pull $A$ back by
Frobenius of the base alone and push it to $\PP^1$. This direct image
is torsion-free and splits into lines. Its $H^0$ second difference at
twists $0,-1,-2$ counts degree-zero line summands and is nonnegative.
The same dimensions equal $h^0((E_j)_q)$. Divide by $q$ and pass to
the limit. The final identity is algebraic substitution.
\end{proof}

The pair $(D_A,c)$, where $D_A=\alpha S+\eta F$, is intrinsic as a
numerical divisor and a scalar. Indeed two affine formulas agreeing
on every smooth ample curve agree on two sufficiently large multiples
of each ample class, which first identifies the divisor and then the
constant. Notice that $\tau$ in \eqref{eq:curve-h0} cannot be suppressed
as an unspecified bounded error: it is multiplied by $q-1$ above.
\subsection{Two distinct optimizations}
Let $\pi_Q:T_Q\to T$ be Frobenius of the base, of degree $Q=p^s$,
using the appropriate field twist so that it is a $k$-morphism.
For a graph $\Gamma$ of a finite map $B_{0,Q}\to\PP^1$ of degree
$v_0>0$, one has $\Gamma^2=2v_0$. Flat base change multiplies
$\kappa$ by $Q$, while $\alpha,\tau$ remain unchanged. Thus
\begin{equation}\label{eq:graph-defect}
 \delta(\pi_Q^*A,\Gamma)=\alpha v_0+Q\kappa-\tau.
\end{equation}

\begin{theorem}\label{thm:ruled-optimization}
With the limit in each defect taken first at fixed $Q,\Gamma$,
\begin{equation}\label{eq:graph-cost}
 \lim_{Q\to\infty}\inf_{\Gamma}
 \frac{\delta(\pi_Q^*A,\Gamma)^2}{Q\Gamma^2}=2\alpha\kappa.
\end{equation}
On the original surface the large-curve energy is instead
\begin{equation}\label{eq:large-curve-energy}
 \mathcal E_\infty(A):=\lim_{M\to\infty}
 \inf_{C^2\ge M}\frac{\delta(A,C)^2}{C^2}
 =D_A^2=2\alpha\eta,
\end{equation}
where $C$ is smooth, integral and ample. In particular
$\cJ_T(A)\le2\alpha\kappa$; \eqref{eq:graph-cost} is not an asserted
formula for the full all-cover cost.
\end{theorem}
\begin{proof}
For $\alpha,\kappa>0$ the expression in \eqref{eq:graph-cost} is
$(\alpha v_0+Q\kappa-\tau)^2/(2Qv_0)$. Its continuous minimum is
$2\alpha(\kappa-\tau/Q)$ for large $Q$. Choose an integer $v_0$
nearest to $(Q\kappa-\tau)/\alpha$. Every sufficiently large degree
occurs as the degree of a map from $B_{0,Q}$ to $\PP^1$: a line of
such degree is generated, and two general sections have no common
zero. The genus is unchanged, so this applies to the chosen degrees.
If $\kappa=0$, keep one admissible degree fixed. If $\alpha=0$, then
$\beta_1=0$ and hence $\kappa=0$ as well. These observations handle
the endpoints.

The affine law gives $\delta=D_AC-c$ with $D_A$ nef. If $D_A^2>0$,
the divisor index theorem supplies the lower bound as $C^2\to\infty$.
For the upper bound take very ample external-product classes
approaching large multiples of $D_A$ after adding a fixed ample
class. The coefficients are rational by strong HN stabilization.
If $\alpha=0<\eta$, keep $u$ sufficiently large and fixed and let
$v_0$ grow; if $\eta=0<\alpha$, keep $v_0$ sufficiently large and
fixed and let $u$ grow. The numerator stays bounded while $C^2$
tends to infinity. If both coefficients vanish,
\eqref{eq:ruled-nonnegative} gives $\delta=0$. Bertini supplies the
smooth members used here.
\end{proof}

\begin{example}[The full cost can be strictly smaller]\label{ex:graph-strict}
On $T=\PP^1\times\PP^1$, let $Q$ be the quotient in
$0\to\OO(-1,-1)\to\OO^3\to Q\to0$ for three generating sections,
and put $A=Q\oplus\OO(1,0)$. Then
$E_0\simeq\OO^5$, $E_1\simeq\OO(-1)\oplus\OO$, and $E_2=0$.
Thus $\alpha=2$, $\kappa=\eta=\tau=\beta_1=1$, $c=1$, and
$\delta(A,C)=2v_0+u-1$. The diagonal curve has defect coefficient
$2$ and square $2$. The universal lower bound $2b=2\beta_1=2$
therefore gives
\[
 \cJ_T(A)=2<4=2\alpha\kappa=\mathcal E_\infty(A).
\]
In particular the outer limit in \eqref{eq:graph-cost} cannot be
replaced by the infimum over all base-cover degrees.
\end{example}

\subsection{Negative tails and the actual equality pencil}
List the negative normalized slope magnitudes with multiplicity as
\[
 x_1\ge\cdots\ge x_m>0\quad(E_1),\qquad
 y_1\ge\cdots\ge y_n>0\quad(E_0).
\]
\begin{theorem}\label{thm:interlacing}
If $m=0$, then $n=0$. If $m>0$, then
\begin{equation}\label{eq:interlacing}
 n\le m-1,\qquad y_j\le x_{j+1}\quad(1\le j\le n).
\end{equation}
When $m>0$, consequently
\begin{equation}\label{eq:negative-bound}
 \kappa\ge x_1,\qquad
 \beta_1\le m\kappa,\qquad
 \deg\ch_2(A)\ge\gamma_1-m\kappa.
\end{equation}
For $m>0$, equality in the last bound holds exactly when, after a
common sufficiently high Frobenius base pullback of degree $Q$, the
negative HN quotients are
\begin{equation}\label{eq:negative-lines}
 N_1\simeq R^{\oplus m},\qquad
 N_0\simeq R^{\oplus(m-1)},\qquad \deg R=-Q\kappa<0.
\end{equation}
Under these identifications their quotient pencil is the dual of
the complete evaluation sequence of $\OO_{\PP^1}(m-1)$, tensored by
$\OO_{\PP^1}(-1)\boxtimes R$. This classifies the negative quotient
pencil, not all of $A$.
\end{theorem}
\begin{proof}
First work at a stage where both HN filtrations are strong. For $t>0$
let $Q_j(t)$ be the HN quotient containing exactly the slopes less
than $-t$, and let $n_j(t)$ be its rank. Put
$P_0(t)=\ker(E_0\to Q_0(t))$. Since $H^0(Q_0(t))=0$, all global
sections of $A$, identified with $H^0(E_0)$, factor through
$f^*P_0(t)$. Generation of $A$ makes $f^*P_0(t)\to A$ surjective.
Using \eqref{eq:relative-eval} therefore gives a surjection
\[
 \OO(-S)\otimes f^*E_1\longrightarrow f^*Q_0(t).
\]
Write $P_1(t)=\ker(E_1\to Q_1(t))$. The slope vanishing on $B_0$
gives
\[
 \operatorname{Hom}_T(\OO(-S)\otimes f^*P_1(t),f^*Q_0(t))
 \simeq H^0(\PP^1,\OO(1))\otimes
 \operatorname{Hom}_{B_0}(P_1(t),Q_0(t))=0.
\]
Thus the surjection factors through $Q_1(t)$.
On every $\PP^1$ fibre it is a surjection
$\OO(-1)^{n_1(t)}\to\OO^{n_0(t)}$. Equal positive ranks are
impossible: their determinant would be a nowhere-zero section of
$\OO(n_0(t))$. Hence
\[
 n_1(t)>0\ \Longrightarrow\ n_1(t)-n_0(t)\ge1,
 \qquad n_1(t)=0\ \Longrightarrow\ n_0(t)=0.
\]
Normalize the slopes by the common Frobenius degree. Thresholds
between consecutive magnitudes give exactly \eqref{eq:interlacing}.
Integration of the tail counts gives $\kappa\ge x_1$, and
$\beta_1\le mx_1\le m\kappa$. Equality requires all $x_i=x_1$,
$n=m-1$, and $y_j=x_1$ for all $j$.

At a stabilized common stage, equality therefore supplies an actual
surjection
$\OO(-1)\otimes f^*N_1\to f^*N_0$ of ranks $m,m-1$, both base
slopes equal to $-Q\kappa$. Its kernel is
$\OO(-m)\otimes f^*R$, where
$R=\det N_1\otimes(\det N_0)^{-1}$ and $\deg R=-Q\kappa$.
Dualize and twist by $\OO(-1)$:
\[
 0\to\OO(-1)\otimes f^*N_0^\vee\to f^*N_1^\vee
 \to\OO(m-1)\otimes f^*R^{-1}\to0.
\]
Push to $B_0$. Both cohomology groups of $\OO_{\PP^1}(-1)$ vanish,
so $N_1^\vee\simeq H^0(\OO(m-1))\otimes R^{-1}$. By adjunction
the displayed map is the complete evaluation map. Its kernel gives
$N_0\simeq R^{\oplus(m-1)}$, proving \eqref{eq:negative-lines} and the pencil
assertion. Conversely those negative quotients give
$\beta_1=m\kappa$. The case $m=1$ includes $N_0=0$ without change.
\end{proof}

\begin{corollary}[Sharpness of the tail bound and the zero endpoint]
\label{cor:negative-tail-sharp}
If $m>0$, then $\kappa=x_1$ if and only if
$n=m-1$ and $y_j=x_{j+1}$ for every $1\le j\le n$.
For arbitrary $m$, one has
\begin{equation}\label{eq:kappa-nef}
 \kappa=0\quad\Longleftrightarrow\quad\beta_1=0
 \quad\Longleftrightarrow\quad E_1\text{ is nef}.
\end{equation}
If $n_j(t)$ now denotes the tail rank at a normalized threshold $t>0$,
then every nonnegative locally integrable weight $w$ satisfies
\begin{equation}\label{eq:weighted-tails}
 \int_0^\infty w(t)(n_1(t)-n_0(t))\,dt
 \ge \int_0^{x_1}w(t)\,dt,
\end{equation}
with the convention $x_1=0$ if $m=0$.
\end{corollary}
\begin{proof}
By \eqref{eq:interlacing},
\[
 \kappa-x_1
 =\sum_{j=1}^n(x_{j+1}-y_j)+\sum_{i=n+2}^m x_i
 \qquad(m>0).
\]
All terms are nonnegative and every omitted magnitude is strictly
positive, which proves the first assertion. If $m>0$, then
$\kappa\ge x_1>0$ and $\beta_1>0$; if $m=0$, then $n=0$, so both
vanish. Proposition~\ref{prop:curve-beta-extra} identifies $\beta_1=0$
with nefness of $E_1$. Finally the
pointwise tail-rank inequality in the proof of
Theorem~\ref{thm:interlacing} gives \eqref{eq:weighted-tails}
after multiplication by $w$ and integration.
\end{proof}

\begin{example}\label{ex:ruled-sharp}
Choose $a\ge1$ and a very ample line $R$ on $B_0$, of degree $d>0$,
with $H^1(R)=0$. Three general sections of $\OO(a)\boxtimes R$ have
no common zero on the surface, giving
\[
 0\to\OO(-a)\boxtimes R^{-1}\to\OO_T^3\to A\to0.
\]
Here $\deg\ch_2(A)=-ad$, $E_1=(R^{-1})^{\oplus a}$, and
$E_0\simeq\OO^3\oplus(R^{-1})^{\oplus(a-1)}$; the latter splitting uses
$H^1(R)=0$. Thus $\alpha=m=a$, $\kappa=d$ and $\tau=0$.
The bounds are equalities. The generated $A$ cannot split into lines:
generated line summands would have nonnegative squares, contradicting
its negative second character. 
\end{example}

\begin{example}\label{ex:orders-differ}
If $g(B_0)\ge1$ and $R$ is generated of degree $d>0$, let
$A=\OO_{\PP^1}(1)\boxtimes\OO_{B_0}\oplus f^*R$.
Then $\alpha=\tau=1$, $\eta=d$, and $\kappa=0$, so
\[
 \delta(A,C)=(v_0-1)+d(u-1),\qquad\mathcal E_\infty(A)=2d.
\]
No fixed smooth ample curve on the original surface has zero defect: it would require
$u=v_0=1$, hence a degree-one map $B_0\to\PP^1$. Nevertheless the
Frobenius-base graph optimization is zero, so $\cJ_T(A)=0$.
This separates zero all-cover cost from zero defect on a curve of
the original surface, and from the large-curve energy.
\end{example}

\section{Exact source laws and the non-uniruled cost gap}
\label{sec:curve-sources}
The defect of a surface presentation satisfies an exact affine law for two classes of sources. For curve-bundle sources, consider an actual exact sequence
\begin{equation}\label{eq:curve-source-sequence}
 0\longrightarrow N=\bigoplus_{i=1}^t f_i^*V_i
 \longrightarrow P\longrightarrow A\longrightarrow0
\end{equation}
on a smooth surface $T$, where $A$ is generated, each
$f_i:T\to B_i$ is surjective with $f_{i*}\OO_T=\OO_{B_i}$,
$B_i$ is a smooth projective curve, and $P$ is a sum of ample or
trivial lines. The bundles $V_i$ are arbitrary.

\subsection{An exact defect law that survives finite covers}
For a bundle $V$ on a smooth curve $B$, write
\[
 \beta_B(V)=\lim_q q^{-1}h^1(B,V_q).
\]
This is the negative strong-HN moment used above. The following
elementary argument also supplies the bounded error and its scaling
without a stability hypothesis.

\begin{lemma}\label{lem:curve-tensor}
For a fixed coherent sheaf $W$ on $B$ and arbitrary bundles $E$ of
fixed rank,
\[
 h^1(B,E\otimes W)=\rk(W)h^1(B,E)+O_W(1),
\]
with error independent of $E$. Consequently
$h^1(B,V_q)=q\beta_B(V)+O(1)$, and for every finite map of smooth
curves $g:B'\to B$,
\begin{equation}\label{eq:curve-beta-scale}
 \beta_{B'}(g^*V)=\deg(g)\beta_B(V).
\end{equation}
Inseparable maps are included.
\end{lemma}
\begin{proof}
Remove the torsion of $W$, which has no $H^1$ after tensoring.
For its locally free quotient choose a full-rank injection
$\OO(-aH)^w\to W$ with torsion cokernel of fixed length, where
$H$ is effective and $w=\rk W$. Tensoring by $E$ changes the length
by the fixed factor $\rk E$. Twisting $E$ by $-aH$ changes its
$H^1$ by at most $(\rk E)a\deg H$. This proves the estimate.
Apply it to $W=F_*\OO_B$, of rank $p$, to obtain
$h^1(V_{pq})=p h^1(V_q)+O(1)$. Summing the geometric tail gives the
limit and bounded remainder. Apply it to the rank-$\deg g$ bundle
$g_*\OO_{B'}$ and use projection formula to prove
\eqref{eq:curve-beta-scale}.
\end{proof}

\begin{proposition}[The negative slope moment]\label{prop:curve-beta-extra}
The function $\beta_B$ is additive on direct sums, and
\begin{equation}\label{eq:curve-beta-dual}
 \beta_B(V)-\beta_B(V^\vee)=-\deg V,\qquad
 \beta_B(M)=\max(0,-\deg M)
\end{equation}
for every line bundle $M$. Moreover $\beta_B(V)=0$ if and only if
$V$ is nef (in the quotient convention on its projective bundle), and
\begin{equation}\label{eq:curve-beta-quotient}
 \beta_B(V)=
 \sup_{\substack{g:B'\to B\;\mathrm{finite}\\g^*V\twoheadrightarrow Q}}
 \frac{\max(0,-\deg Q)}{\deg g},
\end{equation}
where $B'$ is smooth integral projective and $Q$ is a vector-bundle
quotient of any rank, allowing the zero quotient.
\end{proposition}
\begin{proof}
Additivity follows from cohomology. Serre duality, the fixed-sheaf
estimate of Lemma~\ref{lem:curve-tensor} for $\omega_B$, and curve
Riemann--Roch give \eqref{eq:curve-beta-dual}.

If $V$ is nef, then every $V_q$ is nef. Choose an effective divisor
$G$ of degree $m=\max(0,2g(B)-1)$. There is no nonzero morphism
$V_q\to\omega_B(-G)$: its image would be a line-bundle quotient
of negative degree. By restriction to $G$ and Serre duality,
$h^1(B,V_q)\le m\rk V$, so $\beta_B(V)=0$.
Conversely, if the tautological quotient line on the projective
bundle is not nef, normalize a curve of negative degree for it.
Such a curve is not vertical, and it gives a finite $g:B'\to B$
and a quotient line $g^*V\twoheadrightarrow M$ of negative degree.
Frobenius pullback and $H^1$ preserve the quotient on a curve.
Thus $\deg(g)\beta_B(V)\ge-\deg M>0$ by
\eqref{eq:curve-beta-scale} and \eqref{eq:curve-beta-dual}.

In the same way, every quotient in \eqref{eq:curve-beta-quotient}
satisfies $\deg(g)\beta_B(V)\ge\beta_{B'}(Q)\ge\max(0,-\deg Q)$.
For the reverse inequality let $Q_q$ be the quotient of $V_q$ by
its nonnegative-slope Harder--Narasimhan part $V_{q,+}$.
Then $H^0(Q_q)=0$. The same fixed-divisor argument applied to
$V_{q,+}$, whose minimum slope is nonnegative, bounds its $H^1$
independently of $q$. Riemann--Roch and the cohomology sequence
give $h^1(V_q)=-\deg Q_q+O(1)$.
The relative Frobenius from the inverse scalar twist of $B$ is a
finite map of degree $q$ and yields this quotient after preserving
dimensions and degrees by scalar twist. Divide by $q$ and let
$q\to\infty$.
\end{proof}

For example, the exact sequence
$0\to\OO_{\PP^1}(-1)\to\OO_{\PP^1}^2\to\OO_{\PP^1}(1)\to0$
has negative moments $1,0,0$. Thus this moment is not additive in
$K_0$; it depends on the actual curve bundle.

Let $F_i$ be the numerical fibre class of $f_i$, and put
\[
 \beta_i=\beta_{B_i}(V_i),\qquad
 D_A=\sum_i\beta_i F_i,\qquad \vartheta_A=\sum_i\beta_i.
\]
The class $D_A$ is nef.

\begin{theorem}\label{thm:curve-sources}
For every smooth integral ample curve $C\subset T$, with
$d_i=\deg(f_i|_C)=F_iC$,
\begin{equation}\label{eq:curve-source-defect}
 k_q(A,C)=q\sum_i(d_i-1)\beta_i+O_C(1),\qquad
 \delta(A,C)=D_AC-\vartheta_A.
\end{equation}
The pair $(D_A,\vartheta_A)$ is intrinsic among presentations of
type \eqref{eq:curve-source-sequence}. For every finite smooth
surface cover $\pi:T'\to T$, the pulled-back presentation again
has this form after Stein factorization, and its defect divisor is
$D_{\pi^*A}=\pi^*D_A$. Moreover,
\begin{equation}\label{eq:source-large-energy}
 \mathcal E_\infty(A)=D_A^2,\qquad \cJ_T(A)\le D_A^2.
\end{equation}
\end{theorem}
\begin{proof}
First consider one source $f^*V$ and put $g=f|_C$, $d=\deg g$.
The curve has positive degree on the generic fibre, so
$f_*\OO_T(-C)=0$. Applying $f_*$ to its divisor sequence gives
\[
 0\to g_*\OO_C/\OO_B\to R^1f_*\OO_T(-C)
                 \to R^1f_*\OO_T\to0.
\]
Denote the last two sheaves by $R,S$. Their ranks differ by $d-1$.
The restriction long exact sequence and Leray identify its $H^1$
cokernel with the kernel of the surjection
\[
 H^1(B,V_q\otimes R)\longrightarrow H^1(B,V_q\otimes S).
\]
Surjectivity follows because coherent sheaves on $B$ have no $H^2$.
Lemma~\ref{lem:curve-tensor} makes this kernel dimension
$(d-1)q\beta_B(V)+O(1)$, including torsion in $R,S$.
This calculation does not discard the potentially large extra
Leray term in $H^1(T,f^*V_q)$.

Restriction of $P_q$ to $C$ is eventually surjective on sections:
use Serre vanishing for its ample lines and constant functions for
its trivial lines. Both $h^1(T,P_q)$ and $h^1(C,P_q|_C)$ are bounded.
In the two cohomology sequences for
\eqref{eq:curve-source-sequence}, let
$U_T=\ker[H^1(T,N_q)\to H^1(T,P_q)]$ and
$U_C=\ker[H^1(C,N_q|_C)\to H^1(C,P_q|_C)]$.
Surjectivity of section restriction for $P_q$ identifies the
restriction cokernel for $A_q$ with $\coker(U_T\to U_C)$.
If $R_q:H^1(T,N_q)\to H^1(C,N_q|_C)$ is the full cohomology map,
then
\begin{equation}\label{eq:source-transfer-error}
 -h^1(C,P_q|_C)\le k_q(A,C)-\dim\coker R_q\le h^1(T,P_q).
\end{equation}
Indeed the defect changes by the negative codimension of $U_C$
plus the drop in the rank of $R_q$ when its domain is restricted
to $U_T$. Adding the source calculations proves
\eqref{eq:curve-source-defect}. Two affine formulas agreeing on
smooth members of $|mH|$ for two large $m$ first have the same offset,
then the same pairing with every very ample $H$, hence the same
numerical divisor.

For a fixed finite cover, factor $f_i\pi=g_i f'_i$, where
$f'_i:T'\to B'_i$ has $f'_{i*}\OO_{T'}=\OO_{B'_i}$ and
$g_i:B'_i\to B_i$ is finite of degree $e_i$. Normality in Stein
factorization makes $B'_i$ a smooth curve. Put $V'_i=g_i^*V_i$.
Finite pullback preserves the ample-or-trivial condition on $P$,
and
\[
 \beta'_i=e_i\beta_i,\qquad \pi^*F_i=e_iF'_i,
 \qquad\sum_i\beta'_iF'_i=\pi^*D_A.
\]
The new offset is $\sum_i e_i\beta_i$; it need not be a common
multiple of the old one.

For the energy lower bound use the index inequality
$D_AC\ge\sqrt{D_A^2C^2}$ and let $C^2\to\infty$.
For the upper bound choose points $b_i\in B_i$ and a very ample $H$.
For large $m$, all active lines $\OO_{B_i}(\lfloor m\beta_i\rfloor b_i)$
are generated. Thus $H+\sum_i f_i^*(\lfloor m\beta_i\rfloor b_i)$
is very ample and has smooth integral members $C_m$.
If $D_A^2>0$, then $C_m^2=m^2D_A^2+O(m)$ and
$D_AC_m-\vartheta_A=mD_A^2+O(1)$. If $D_A\ne0$ but $D_A^2=0$,
all active fibre classes have zero mutual intersections and lie on
the same isotropic ray by the index theorem. The numerator is then
constant while $C_m^2\to\infty$. If $D_A=0$, all $\beta_i=0$.
These facts prove the energy formula; the identity cover gives
the cost upper bound.
\end{proof}
The affine identity \eqref{eq:curve-source-defect} itself does not
require generation of $A$: its proof uses the actual locally free
sequence and the hypotheses on $P$ and the sources.

\begin{corollary}[Zero defect and finite-cover energy]\label{cor:curve-source-zero}
In \eqref{eq:curve-source-sequence}, $\delta(A,C)=0$ if and only if
$C$ is a section of every $f_i$ for which $V_i$ is not nef.
For any finite smooth surface cover $\pi$ of degree $a$,
\begin{equation}\label{eq:curve-source-cover-energy}
 \frac{\mathcal E_\infty(\pi^*A)}{a}=\mathcal E_\infty(A).
\end{equation}
If the Cartier pullback $C'=\pi^*C$ is smooth and integral, then,
with the Stein degrees $e_i$ used above,
\begin{equation}\label{eq:curve-source-pullback-defect}
 \delta(\pi^*A,C')=a\delta(A,C)+\sum_i(a-e_i)\beta_i.
\end{equation}
If in addition every active $f_i$ has geometrically integral generic
fibre, then
\begin{equation}\label{eq:curve-source-pullback-cost}
 \frac{\delta(\pi^*A,C')^2}{a(C')^2}
 \ge \frac{\delta(A,C)^2}{C^2}.
\end{equation}
\end{corollary}
\begin{proof}
Every term $(d_i-1)\beta_i$ is nonnegative. By
Proposition~\ref{prop:curve-beta-extra}, the positive $\beta_i$ are
exactly the non-nef sources, and a finite degree-one map of smooth
projective curves is an isomorphism. The energy identity follows
from $(\pi^*D_A)^2=aD_A^2$. The affine formula on the pulled-back
curve gives \eqref{eq:curve-source-pullback-defect}.
Under the extra generic-fibre hypothesis, $k(T)$ is regular over
$k(B_i)$ and is linearly disjoint from the finite extension
$k(B'_i)/k(B_i)$. Its compositum with this extension is inside
$k(T')$, so $e_i\le a$. Use $(C')^2=a C^2$ and
$\delta(\pi^*A,C')\ge a\delta(A,C)$.
\end{proof}
The cover identity concerns the iterated energy limit on each fixed
surface. Inseparable pullback can give a nonreduced curve, which is
not among the curves in \eqref{eq:cost}. In the curve-source class the
condition $D_A^2=0$ is equivalent to all active fibre classes being
proportional, or all $\beta_i$ being zero.

\begin{remark}[The general source increment]\label{rem:source-adjoint}
For any vector bundle $N$ on a smooth surface, with no curve-source
hypothesis, restriction and surface duality give the exact identity
\begin{equation}\label{eq:source-adjoint-increment}
\begin{split}
 \dim\coker[H^1(T,N_q)\to H^1(C,N_q|_C)]
   &= h^0(T,N_q^\vee\otimes\omega_T(C))\\[-2pt]
   &\quad-h^0(T,N_q^\vee\otimes\omega_T).
\end{split}
\end{equation}
Indeed the cokernel on the left is the kernel of the map
$H^2(N_q(-C))\to H^2(N_q)$, whose dual is the cokernel of an
injective section map. Consequently \eqref{eq:source-transfer-error}
applies to any actual presentation with eventually surjective
section restriction for $P_q$ and bounded $H^1(P_q)$ on the surface
and on the curve. Formula \eqref{eq:source-adjoint-increment} holds
for every $q$, whereas the affine laws use additional source
hypotheses.
\end{remark}

\subsection{Globally generated line sources}\label{subsec:generated-line-sources}
Consider an exact sequence of vector bundles
\begin{equation}\label{eq:generated-source-sequence}
 0\to N=\bigoplus_i\OO_T(-D_i)\to P\to A\to0,
\end{equation}
where each $\OO_T(D_i)$ is globally generated and $P$ is a sum of
ample or trivial lines. The complete linear system of each $D_i$
has Stein factor $f_i:T\to B_i$ with $f_{i*}\OO_T=\OO_{B_i}$ and
$\OO_T(D_i)=f_i^*M_i$, where $M_i$ is ample on the normal image
in the Stein factorization if the image has positive dimension.
A zero-dimensional image gives a trivial line. A curve image
gives a smooth projective curve. A surface image gives a
birational morphism to a normal projective surface; in this case
$D_i$ is big and nef but may contract curves. Put
\begin{equation}\label{eq:generated-source-data}
 D_A=\sum_i D_i,\qquad
 \vartheta_A=\sum_{\dim B_i=1}\deg M_i.
\end{equation}

\begin{theorem}[The generated-source affine law]\label{thm:generated-source-law}
For every fixed smooth integral ample curve $C$,
\begin{equation}\label{eq:generated-source-defect}
 k_q(A,C)=q(D_AC-\vartheta_A)+O_C(1),\qquad
 \delta(A,C)=D_AC-\vartheta_A .
\end{equation}
The defect coefficient is zero exactly when there are no big
sources and $C$ is a section of every nontrivial curve source.
The pair $(D_A,\vartheta_A)$ is intrinsic, in the numerical
divisor space and in $\R$, respectively, among both classes
\eqref{eq:curve-source-sequence} and
\eqref{eq:generated-source-sequence}, whenever the indicated
presentations exist. Furthermore
\begin{equation}\label{eq:generated-source-energy}
 \mathcal E_\infty(A)=D_A^2 .
\end{equation}
In particular, for a generated $A$, $\cJ_T(A)\le D_A^2$.
\end{theorem}
\begin{proof}
Equation~\eqref{eq:source-transfer-error} applies, so we compute
the source cohomology cokernel distributively.

For a big source, write $D_i=f^*M$ with $f:T\to B$ proper
birational and $B$ a normal surface. The exceptional image is
supported at finitely many points, and $R^1 f_*\OO_T$ has finite
support. Normal surfaces are Cohen--Macaulay; Serre duality and
Serre vanishing give $H^1(B,M^{-q})=0$ for large $q$. By the
projection formula and the Leray sequence,
\begin{equation}\label{eq:big-source-bounded}
 h^1(T,\OO_T(-qD_i))\le
 h^0(B,R^1 f_*\OO_T\otimes M^{-q})=O(1).
\end{equation}
No Kodaira vanishing is used. Since $D_iC>0$,
Riemann--Roch gives $h^1(C,\OO_C(-qD_i))=qD_iC+g(C)-1$.
The bounded image of surface cohomology yields the coefficient
$D_iC$. For a curve source, apply the cohomology calculation in
the proof of Theorem~\ref{thm:curve-sources} to $V=M_i^{-1}$:
its coefficient is $(\deg(f_i|_C)-1)\deg M_i$ by
\eqref{eq:curve-beta-dual}. A trivial source contributes only
$O(1)$. Summation proves the affine law and its zero criterion.

The uniqueness argument in Theorem~\ref{thm:curve-sources}
depends only on the affine identity for every sufficiently large
smooth member of $|mH|$, for arbitrary very ample $H$. It therefore
applies to either type of presentation and compares the two
types when both exist.

The lower energy bound is the Hodge-index inequality for nef
$D_A$, as before. For the upper bound fix very ample $H$ and take
smooth integral $C_m\in|H+mD_A|$, which is very ample by generation
of $D_A$. If $D_A$ is not numerically zero, then $HD_A>0$ and
\begin{equation}
 C_m^2=H^2+2mHD_A+m^2D_A^2,\qquad
 \delta(A,C_m)=HD_A+mD_A^2-\vartheta_A.
\end{equation}
The ratio tends to $D_A^2$, also when $D_A^2=0$. If $D_A=0$
numerically, each generated source is trivial: their nonnegative
degrees against $H$ sum to zero and a nontrivial generated line
has positive degree against $H$. Thus $\vartheta_A=0$ and all
defect coefficients vanish.
\end{proof}

\begin{remark}[Exact error for ample dual sources]\label{rem:ample-source-error}
If all $m$ dual source lines $D_i$ of \eqref{eq:generated-source-sequence}
are ample, let $g=g(C)$ and let $n_0$ be the number of trivial line
summands of $P$. For every sufficiently large $q$ one has
\begin{equation}\label{eq:ample-source-exact}
 k_q(A,C)=q\sum_iD_iC+m(g-1)-\rk\theta_q,
 \qquad 0\le\rk\theta_q\le n_0g,
\end{equation}
where $\theta_q:H^1(C,N_q|_C)\to H^1(C,P_q|_C)$ is the actual induced
map. Indeed duality and Serre vanishing make $H^1(T,N_q)=0$,
so all sections of $A_q$ lift to $P_q$ on $T$. Restriction of
$P_q$ is onto for large $q$. The restriction cokernel is therefore
$\ker\theta_q$. Curve Riemann--Roch gives each negative-source dimension
$qD_iC+g-1$, while only the trivial summands of $P_q|_C$ can contribute
to $H^1$ for large $q$. This proves the displayed rank bound and identity
for every actual locally free quotient in the presentation, with no
restriction on its matrix.
\end{remark}

\begin{corollary}[Zero energy and finite covers]\label{cor:generated-source-cover}
In the generated-line-source class, $\mathcal E_\infty(A)=0$ if
and only if every nonzero $D_i$ lies on one nef isotropic ray,
or all $D_i=0$. For any finite smooth surface cover $\pi:T'\to T$
of degree $a$, the pulled-back presentation retains this type
and
\begin{equation}\label{eq:generated-source-cover}
 D_{\pi^*A}=\pi^*D_A,\qquad
 \frac{\mathcal E_\infty(\pi^*A)}{a}=\mathcal E_\infty(A).
\end{equation}
Its offset is recomputed from the curve-source Stein degrees;
it need not scale by $a$.
\end{corollary}
\begin{proof}
In the square of the sum of the nef $D_i$, all pairwise
intersections and individual squares are nonnegative.
If the square vanishes, there is no big source, and the nonzero
nef isotropic sources have zero pairwise intersection. The Hodge
index theorem makes them proportional. The converse is immediate.
Finite pullback preserves generation, ampleness and exactness.
The images retain their dimensions; for a curve source use its
new Stein factorization as in Theorem~\ref{thm:curve-sources}.
The total source divisor pulls back, and its square scales by $a$.
\end{proof}

For zero-energy presentations of either kind the source
$\ch_2(N)$ has numerical degree zero. Hence
$\deg\ch_2(A)=\deg\ch_2(P)\ge0$ directly from Chern additivity.
For generated $A$ the main cost inequality also gives
$\deg\ch_2(A)\ge-D_A^2/2$.
The latter can be sharp for a big source.

\begin{example}[Big sources and small-curve zeros]\label{ex:generated-source-controls}
For any big generated $D$, even if nonample, take a general
subbundle inclusion $\OO_T(-D)\to\OO_T^3$ using three sections
with no common zero, and let $A_D$ be its generated quotient.
On every finite smooth cover its defect is the intersection
with the pulled-back $D$, so the Hodge index theorem and
\eqref{eq:generated-source-energy} give
\begin{equation}\label{eq:generated-source-sharp}
 -2\deg\ch_2(A_D)=D^2=\cJ_T(A_D)=\mathcal E_\infty(A_D).
\end{equation}
On the other hand, on $\PP^1\times\PP^1$ take
$A=\OO(1,0)\oplus\OO(0,1)$. Its usual evaluation presentation has
$D_A=F_1+F_2$, where $F_i$ are ruling classes,
$\vartheta_A=2$ and $\mathcal E_\infty(A)=2$.
For a diagonal curve $C$ the two restriction maps are
surjective at every Frobenius stage, so $\delta(A,C)=\cJ_T(A)=0$.
Thus the fixed-curve and large-curve costs need not agree.
\end{example}

The distinction also appears for fibrewise restriction.
On $\PP^1_x\times\PP^1_y$ with first projection $f$, take
$A=\OO(0,a)$ for $a>0$. Restrictions to individual fibres of
$f$ are isomorphisms for every $q$. If $C_n$ is a smooth curve
of type $(n+1,1)$, it has genus zero, $C_n^2=2(n+1)$, and
$A_q|_{C_n}$ has degree $qa(n+1)$. Surface restriction is
injective because $H^0(\OO(-n-1,qa-1))=0$. Hence
\begin{equation}\label{eq:source-fibrewise-gap}
 k_q(A,C_n)=qan,\qquad
 \frac{\delta(A,C_n)^2}{C_n^2}
   =\frac{a^2n^2}{2(n+1)}\longrightarrow\infty.
\end{equation}

\subsection{Positive sections and uniruledness}
We call a surface uniruled if a product of a curve and $\PP^1$
dominates it rationally; the dominant map may be inseparable.

\begin{lemma}\label{lem:positive-section}
Let $f:T\to B$ be a morphism to a smooth curve with a section
$C\simeq B$ satisfying $C^2>0$. Then $T$ is uniruled.
More precisely, for $q=p^e$ with $qC^2>4g(B)+5$, there is a
generically finite purely inseparable morphism of degree $q$
from a smooth birationally ruled surface to $T^{(q)}$.
\end{lemma}
\begin{proof}
Base change $T^{(q)}\to B^{(q)}$ along relative Frobenius
$B\to B^{(q)}$. The resulting map $Z_q\to T^{(q)}$ is finite
flat and radicial of degree $q$ \cite[Tag 0FW2]{Stacks}.
The map $f$ is smooth along its section: its differential has
the section differential as a right inverse. Thus $Z_q$ is smooth
near the pulled-back section $C_q\simeq B$.
Its underlying space is irreducible by radiciality, and it is
generically reduced. On an affine open above a domain in $T^{(q)}$,
flatness embeds its ring into the generic fibre, which is a field.
Hence $Z_q$ is integral.

The Cartier pullback of $C^{(q)}$ is exactly $C_q$, with
multiplicity one; its normal line has degree $qC^2$.
Normalize and resolve the surface, leaving the regular neighbourhood
of $C_q$ unchanged \cite[Tag 0BGJ]{Stacks}. The smooth projective
result contains the same curve of genus $g(B)$ and square $qC^2$.
Hartshorne's theorem \cite[Theorem 4.1]{HartshorneCurves}, valid
over an algebraically closed field of arbitrary characteristic,
makes it birationally ruled. Its function-field degree over
$T^{(q)}$ is still $q$ and purely inseparable. Twisting back proves
the assertion. Only this auxiliary cover is asserted birationally
ruled; no assertion about the Kodaira dimension of $T$ is used.
\end{proof}

\begin{corollary}[Common sections of distinct fibrations]\label{cor:common-section-fibrations}
If one smooth integral ample curve $C$ is a section of two
fibrations $f_1,f_2$ onto smooth projective curves, either the
fibrations coincide after identifying their bases with $C$, or
$C\simeq\PP^1$. Every fibre of a fibration admitting such an
ample section is irreducible and reduced.
\end{corollary}
\begin{proof}
The image of $(f_1,f_2):T\to C\times C$ contains the diagonal.
If it is a curve it equals the diagonal, proving coincidence.
Otherwise the map is dominant, and the effective pullback of
the diagonal $\Delta$ has positive intersection with the ample
$C$. The projection formula gives
\begin{equation}\label{eq:common-section-genus}
 0<C\cdot(f_1,f_2)^*\Delta=\Delta^2=2-2g(C).
\end{equation}
Thus $g(C)=0$. For a fibre written $\sum_j n_jF_j$,
$\sum_jn_j(CF_j)=1$. Ampleness gives positive integral $CF_j$,
so there is one component of multiplicity one. The fibre is
Cartier on a smooth surface, hence Cohen--Macaulay without
embedded associated points; generic reducedness implies
reducedness.
\end{proof}
In particular, a reducible or nonreduced fibre for an active
curve-bundle source forces $d_i\ge2$ and contributes at least
$\beta_i$ to the defect. If a morphism $\psi:T\to X$ has projective
target containing no nonconstant image of $\PP^1$, any ample
rational curve is contracted, and then $\psi$ is constant:
a hyperplane avoiding its image point but meeting a
positive-dimensional image $\psi(T)$ would pull back to a
nonzero effective divisor disjoint from $C$, contradicting
ampleness. For smooth $X$ every pulled-back positive-codimension
Chow class is then zero. Thus the common-section mechanism with
two distinct active fibrations cannot detect such a class
over $X$.

\subsection{The all-cover quarter bound and its equality geometry}
\begin{theorem}\label{thm:quarter-cost}
Assume \eqref{eq:curve-source-sequence} and that $T$ is not uniruled.
Then
\begin{equation}\label{eq:quarter-bound}
 \boxed{D_A^2/4\le\cJ_T(A)\le D_A^2},\qquad
 \cJ_T(A)=0\ \Longleftrightarrow\ D_A^2=0.
\end{equation}
If $D_A^2>0$, an allowed pair $(\pi,C')$ attains the lower bound
exactly when, in the above Stein factorizations, every active
degree $\deg(f'_i|_{C'})$ is two and $C'$ is numerically
proportional to $\pi^*D_A$. The factor $1/4$ is attained in every
positive characteristic other than two.
\end{theorem}
\begin{proof}
A finite cover $T'$ of $T$ is not uniruled, since a rational
domination of $T'$ would compose to one of $T$.
For a fixed smooth ample $C'\subset T'$, each degree
$d'_i=\deg(f'_i|_{C'})$ is positive. If it were one, the map of
smooth projective curves would be an isomorphism and give a section
of positive square, contradicting Lemma~\ref{lem:positive-section}.
Hence every $d'_i\ge2$. With $D'=\pi^*D_A$,
\[
 \delta(\pi^*A,C')=\sum_i(d'_i-1)\beta'_i
 \ge\tfrac12D'C',\qquad
 (D'C')^2\ge\deg(\pi)D_A^2(C')^2.
\]
The lower bound holds for every allowed pair separately. The upper
bound is \eqref{eq:source-large-energy}. When $D_A^2>0$, equality
in the first inequality means $d'_i=2$ for every $\beta'_i>0$;
equality in the second is precisely numerical proportionality.
The converse is immediate. No minimizer is asserted for other data.

For sharpness let $T=E_1\times E_2$ for elliptic curves, and let
$F_1,F_2$ be their fibre classes. There are no rational curves on
$T$. Take $N=\OO(-F_1)\oplus\OO(-F_2)$ and
$P=\OO(3F_1+3F_2)^{\oplus4}$. A general map $N\to P$ is a subbundle
inclusion: all Hom lines are generated and the rank-drop condition
for a four-by-two matrix has codimension three, greater than two.
Its quotient $A$ is generated. Here $\beta_1=\beta_2=1$,
$D_A=F_1+F_2$, and $D_A^2=2$.

For $p\ne2$, choose separable double maps $E_i\to\PP^1$ with
disjoint branch sets, after moving one by an automorphism of $\PP^1$.
Their fibre product $C\subset T$ is smooth, because one map is
unramified at every point of the product, and integral, because
the distinct quadratic function-field extensions are linearly
disjoint. It has class $2F_1+2F_2$, square eight, and both degrees
$d_i=2$. Thus $\delta(A,C)=2$ and
$\cJ_T(A)=4/8=1/2=D_A^2/4$.
\end{proof}

If an active $\beta_i$ is positive, every individual allowed pair
has positive defect coefficient, even when $D_A^2=0$ and the
infimum is zero. Also every presentation
\eqref{eq:curve-source-sequence} has $b_T(A)=0$: its $H^1(A_q)$
is bounded by $h^1(P_q)+h^2(N_q)=O(q)$, using Leray and
Lemma~\ref{lem:curve-tensor}. The sharp example therefore has
positive cost despite zero complementary quadratic volume.
This supplies information beyond the universal bound $2b$.

\section{Chern data, Grothendieck classes, and restriction costs}\label{sec:k-theory}

\begin{theorem}[A torsion offset at identical rational Chern data]\label{thm:torsion-defect}
In every positive characteristic there are generated rank-two
bundles $A_0,A_\tau$ on the same smooth surface $T$ with
$\ch(A_\tau)=\ch(A_0)$ in the entire rational Chow ring.
There is a nonzero nef isotropic divisor class $D$ such that for
every fixed smooth integral ample $C$ on $T$,
\begin{equation}\label{eq:torsion-defect-coeff}
 \delta(A_\tau,C)=DC,\qquad
 \delta(A_0,C)=DC-1.
\end{equation}
The bundle $A_0$ admits a generated-line-source presentation
\eqref{eq:generated-source-sequence}; $A_\tau$ admits neither
that type nor the curve-bundle-source type
\eqref{eq:curve-source-sequence}.
\end{theorem}
\begin{proof}
Let $E$ be an elliptic curve over $k$ and let $\tau$ be a
nontrivial line bundle in $\operatorname{Pic}^0(E)$ of finite
order $\ell$ prime to $p$. Put $T=\PP^1\times E$ and
\begin{equation}\label{eq:torsion-source-data}
 \mathcal D_0=\OO_{\PP^1}(1)\boxtimes\OO_E,\qquad
 \mathcal D_\tau=\OO_{\PP^1}(1)\boxtimes\tau .
\end{equation}
Their first Chern classes are the same in $\CH^1(T)_\Q$,
namely the nonzero fibre class $D$ of the first projection $f$.
In particular $D^2=0$. The line $\mathcal D_0$ is generated
whereas $\mathcal D_\tau$ has no nonzero sections, although
$\mathcal D_\tau^\ell$ is generated.

Choose a line bundle $L$ of degree $s\ge3$ on $E$ and set
$\mathcal B=\OO_{\PP^1}(1)\boxtimes L$. This line and both
$\mathcal B\otimes\mathcal D_\epsilon$ are very ample
($\epsilon=0,\tau$). Choose three general sections of the latter
line; their common zero locus is empty since three independent
value conditions have codimension three on a surface.
They define actual generated quotient bundles:
\begin{equation}\label{eq:torsion-quotients}
 0\to\mathcal D_\epsilon^{-1}\to\mathcal B^{\oplus3}
      \to A_\epsilon\to0,\qquad \epsilon=0,\tau .
\end{equation}
The Chern character is $3\exp(c_1\mathcal B)-
\exp(-c_1\mathcal D_\epsilon)$, giving the asserted equality.
Writing $B=c_1\mathcal B$, both have rank two, first Chern
class $3B+D$ in rational Chow, and
$\ch_2=\tfrac32 B^2$ of degree $3s>0$.

Fix a smooth integral ample $C$ of genus $g_C$ and put
$d=DC=\deg(f|_C)>0$. Since $q$ is prime to $\ell$,
$\tau^{-q}$ is nontrivial of degree zero. Both cohomology groups
of this line on $E$ vanish, so K\"unneth gives
$H^1(T,\mathcal D_\tau^{-q})=0$ for every $q$.
The restriction to $C$ has degree $-qd$. For large $q$,
both $H^1$ terms of $P_q=(\mathcal B^q)^{\oplus3}$ vanish and
its section restriction is onto. The exact comparison
\eqref{eq:source-transfer-error} gives
\begin{equation}\label{eq:torsion-twisted-defect}
 k_q(A_\tau,C)=qd+g_C-1.
\end{equation}
For the untwisted line, K\"unneth gives
$H^1(T,\mathcal D_0^{-q})=H^1(\PP^1,\OO(-q))$, of dimension
$q-1$. For the finite map $g=f|_C$, the quotient
$g_*\OO_C/\OO_{\PP^1}$ is a vector bundle: torsion-freeness
follows by normality of $\PP^1$ and integrality of the finite
extension. After tensoring by $\OO(-q)$ it has no sections for
large $q$. Thus the surface-to-curve map on $H^1$ is injective
by the cohomology sequence and finite projection formula,
including for inseparable $g$. We get
\begin{equation}\label{eq:torsion-untwisted-defect}
 k_q(A_0,C)=q(d-1)+g_C .
\end{equation}
The difference is exactly $q-1$ for sufficiently large $q$,
proving \eqref{eq:torsion-defect-coeff}.

The presentation \eqref{eq:torsion-quotients} for $A_0$ has
generated dual source. If $A_\tau$ admitted a presentation of
either of the two types, affine-law uniqueness would force
its defect divisor to be numerically $D$ and its offset zero.
For generated line sources, $D^2=0$ rules out big sources;
every nontrivial remaining source comes from a curve and gives
a strictly positive summand in the offset. Thus offset zero
would force the total source divisor to be zero. For curve
bundles the offset is the sum of their nonnegative $\beta_i$,
and zero again forces the defect divisor to be zero. Both
contradict $D\ne0$ numerically.
\end{proof}

Pulling back along multiplication by $\ell$ on the elliptic
factor kills $\tau$ on a finite \'etale cover, so the twisted
source then becomes a generated line source. The two bundles
already have large-curve energy zero on $T$: along $\lvert H+mD\rvert$
for very ample $H$ the numerators in \eqref{eq:torsion-defect-coeff}
are fixed and the self-intersections grow. The difference is the
offset, not the numerical defect divisor. This example concerns
rational Chow data and fixed-curve defects; the following theorem
concerns equality in integral $K_0$ and the optimized all-cover
cost.

\begin{theorem}\label{thm:sameK}
Over every algebraically closed field of positive characteristic there
are a smooth fourfold $X$, an ample integral class $h$, a nonzero
$z\in\CH^2(X)$ with $hz=0$, and a fixed smooth surface $T\subset X$
with $[T]=(h^2-z)/3$, such that for every integer $n\ge1$ two
generated bundles $A_n^0,A_n^+$ satisfy
\begin{align}
 [A_n^0]&=[A_n^+]\quad\text{in integral }K_0(X),\label{eq:K0-equal}\\
 \ch(A_n^0)&=\ch(A_n^+)=(12+6n)+(4+2n)h-z,\label{eq:K0-character}\\
 \cJ_T(A_n^0|_T)&=0,\qquad\cJ_T(A_n^+|_T)=8n^2.\label{eq:K0-cost}
\end{align}
The two bundles have the same actual ample determinant, all integral
Chern classes, and all Euler pairings with perfect complexes.
Moreover $\deg z^2=12$ and $\deg_T\ch_2(A_n^\bullet|_T)=4$.
The common $K_0$ class in \eqref{eq:K0-equal} depends on $n$.
\end{theorem}

\begin{proof}
Take $X=(\PP^1)^4$, with ruling classes $H_i$ and $h=\sum_iH_i$.
The Chow ring has $H_i^2=0$ and $\deg H_1H_2H_3H_4=1$. Let $T$ be
the product of the diagonals $1=3$ and $2=4$, so
\[
 [T]=(H_1+H_3)(H_2+H_4),\qquad z=h^2-3[T].
\]
Explicitly
\[
 z=2H_1H_3+2H_2H_4-H_1H_2-H_1H_4-H_2H_3-H_3H_4.
\]
Multiplication gives $hz=0$, $\deg z^2=12$ and $\deg z[T]=-4$.
These are integral degrees, including in characteristics two and three.

Put $L_{ij}=\OO_X(H_i+H_j)$. On the two indicated factors the sections
\[
 u_0v_0,\qquad u_0v_1+u_1v_0,\qquad u_1v_1
\]
have no common zero in any characteristic: if the first and last
vanish, exactly one cross term is nonzero. They define generated
rank-two quotient bundles
\[
 0\longrightarrow L_{ij}^{-1}\longrightarrow\OO_X^3
 \longrightarrow Q_{ij}\longrightarrow0.
\]
Their complete characters are
\[
 \ch(Q_{ij})=2+H_i+H_j-H_iH_j,\quad
 \ch(L_{ij})=1+H_i+H_j+H_iH_j.
\]
Set
\begin{align*}
 A_0&=L_{12}\oplus L_{14}\oplus L_{23}\oplus L_{34}
                   \oplus Q_{13}^{\oplus2}\oplus Q_{24}^{\oplus2},\\
 U&=(Q_{12}\oplus L_{12})\oplus(Q_{34}\oplus L_{34}),\\
 W&=\bigoplus_{i=1}^4\OO_X(2H_i)\oplus\OO_X^2,\\
 A_n^+&=A_0\oplus U^{\oplus n},\qquad
 A_n^0=A_0\oplus W^{\oplus n}.
\end{align*}
Then $\ch(A_0)=12+4h-z$ and $\ch(U)=\ch(W)=6+2h$.
All terms of degree three and four vanish.

Equality holds already integrally. Write $u_i=[\OO_X(H_i)]-1$ in
$K_0(X)$. The projective-bundle relation gives $u_i^2=0$, hence
\[
 [L_{ij}]=(1+u_i)(1+u_j),\qquad
 [L_{ij}^{-1}]=(1-u_i)(1-u_j).
\]
Consequently
\begin{equation}\label{eq:K0-block}
 [Q_{ij}\oplus L_{ij}]=3-[L_{ij}^{-1}]+[L_{ij}]
       =3+2u_i+2u_j
       =[\OO(2H_i)\oplus\OO(2H_j)\oplus\OO].
\end{equation}
This proves \eqref{eq:K0-equal}. Determinants, integral Chern classes
and Euler pairings follow from the corresponding operations on $K_0$.

Write $x,y$ for the rulings of $T\simeq\PP^1\times\PP^1$; then
$H_1|_T=H_3|_T=x$ and $H_2|_T=H_4|_T=y$. Let $C$ be its diagonal,
with class $H=x+y$ and $C^2=2$. The four positive line summands of
$A_0$ restrict to $\OO_T(1,1)$, whose Frobenius sections restrict
surjectively to $C$ by multiplication of monomials.
The bundles $Q_{13}|_T,Q_{24}|_T$ are pulled back from individual
$\PP^1$ factors, and $C$ maps isomorphically to each. Their section
restrictions, at every Frobenius stage, are isomorphisms. The same
holds for the nontrivial summands of $W|_T$. Thus
\begin{equation}\label{eq:K0-zero-curve}
 k_q(A_0|_T,C)=k_q(A_n^0|_T,C)=0.
\end{equation}
This includes characteristic two, where the middle section on the
diagonal defining $Q_{13}$ becomes zero but the other two still
generate the source dual.

For each of $Q_{12}|_T,Q_{34}|_T$, the source line is $\OO_T(-1,-1)$.
K\"unneth gives $H^1(\OO_T(-q,-q))=0$. On $C\simeq\PP^1$ the
source has $h^1(\OO_C(-2q))=2q-1$, while $H^1(\OO_C)=0$. Therefore
\begin{equation}\label{eq:K0-defect}
 k_q(A_n^+|_T,C)=4nq-2n.
\end{equation}

It remains to prove the lower bound on every allowed cover. If $R$
is ample on a smooth surface and
$0\to R^{-1}\to\OO^t\to Q\to0$, duality and Serre vanishing on
the surface, and Riemann--Roch on any fixed smooth ample curve, give
\begin{equation}\label{eq:Euler-defect}
 k_q(Q,C)=qRC+O_C(1).
\end{equation}
For example its error on the curve is $g(C)-1$ minus the rank of a
map into $H^1(\OO_C)^t$, so is bounded. The positive summand $R$ has
zero eventual defect. The same statements hold after every finite
smooth cover because the pulled-back line remains ample and the
bundle sequence remains exact. On $T$ both source duals are $H$.
Nonnegativity of the remaining summands and the index theorem give
\[
 \delta(\pi^*(A_n^+|_T),C')\ge2n\,\pi^*H C',\qquad
 (\pi^*HC')^2\ge2\deg(\pi)(C')^2.
\]
Every normalized cost is therefore at least $8n^2$.
Equation~\eqref{eq:K0-defect} on the identity cover attains this
value; \eqref{eq:K0-zero-curve} proves the other cost is zero.
\end{proof}

For comparison the paired volumes of these restrictions are
\[
\begin{array}{c|ccc}
 &v_T&b_T&\deg\ch_2\\\hline
 A_n^0|_T&4&0&4\\
 A_n^+|_T&4+2n&2n&4
\end{array}
\]
Each of the $2n$ ample-source quotient blocks has complementary
volume one. Applying Corollary~\ref{cor:directsum} to those separate
blocks already yields the lower bound $8n^2$. The ordinary bound
$2b=4n$ loses their common restriction information.

Thus the all-cover cost does not descend to integral $K_0$.
For each $n$ this common class admits both a zero-cost representative
and a representative of cost $8n^2$. The class varies with $n$;
this does not assert unbounded costs within one fixed $K_0$ class.
The primitive square in the example is positive.

\section{Sharp restriction through normal jets}\label{sec:jets}
Let $X$ be a smooth projective fourfold and $T\subset X$ a smooth
integral surface with normal bundle $N$. For a vector bundle $E$ on
$X$ put
\[
 v_X(E)=\lim_q q^{-4}h^0(X,E_q).
\]
The limit exists with error $O(q^3)$ in the original dimension. Indeed
the proof of Proposition~\ref{prop:growth} applies in dimension four:
fixed twists change sections by $O(q^3)$ after restriction to a very
ample threefold, and $F_*\OO_X$ has rank $p^4$.

\begin{theorem}[Normal-jet inequality]\label{thm:jets}
Let $H$ be nef and big on $T$, and suppose $N(-H)$ is generated at
the generic point by global sections. For every vector bundle $E$ on
$X$, with no generation or stability hypothesis, one has
\begin{equation}\label{eq:jet-bound}
 \boxed{v_T(E|_T)^2\ge6H^2v_X(E)}.
\end{equation}
The coefficient $6$ is optimal. If $v_T(E|_T)=0$, then for every $q$
the map $H^0(X,E_q)\to H^0(T,E_q|_T)$ is injective, and for every
fixed vector bundle $P$ on $X$,
\begin{equation}\label{eq:jet-zero}
 h^0(X,E_q)=O(q),\qquad h^0(X,E_q\otimes P)=O(q).
\end{equation}
Injectivity after a fixed twist is not asserted.
\end{theorem}

\subsection{A rank-independent section profile}
\begin{lemma}\label{lem:profile}
For very ample $H$ on a smooth surface there is a constant $D\ge0$
such that every vector bundle $W$, with
$f_m=h^0(W(-mH))$, satisfies
\begin{equation}\label{eq:finite-profile}
 f_m\le\left(\sqrt{f_0+Dm}-m\sqrt{H^2/2}\right)_+^2
 \qquad(m\ge0).
\end{equation}
The constant does not depend on $W$ or its rank.
\end{lemma}
\begin{proof}
Choose smooth $C\in|H|$, put $c=H^2$, and set $l_m=f_m-f_{m+1}$.
The image of $H^0(\OO((j-i)H))$ on $C$ is nonzero and has dimension
at least $(j-i)c+1-K$, for a fixed $K\ge0$. Lemma~\ref{lem:product}
gives, whenever $j\ge i$ and $l_j>0$,
\[
 l_i\ge l_j+(j-i)c-K,
\]
and also $l_i>0$. Summing the resulting upper bounds for $l_{m+s}$,
\[
 f_m\le\sum_{s\ge0}(l_m+K-sc)_+
       \le\frac{(l_m+K+c)^2}{2c}.
\]
If $f_m>0$, summing the lower bounds for $l_0,\ldots,l_{m-1}$ gives
\[
 f_0\ge f_m+m(l_m-K)+\frac c2m(m+1)
 \ge\left(\sqrt{f_m}+m\sqrt{c/2}\right)^2-(2K+c)m.
\]
Take $D=2K+c$. When $f_m=0$ the assertion is automatic.
\end{proof}

Let $v=v_T(E|_T)$ and first assume $H$ is ample integral. Choose $a$
with $aH$ very ample and write $m=aj+t$, $0\le t<a$. Apply
Lemma~\ref{lem:profile} to $E_q|_T(-tH)$ and the polarization $aH$.
The finitely many initial dimensions are $vq^2+O(q)$. The bound has
support $m\le C_0q$ for fixed $C_0$, and on this entire range gives
\begin{equation}\label{eq:uniform-profile}
 q^{-2}h^0(E_q|_T(-mH))
 \le\left(\sqrt v-\frac mq\sqrt{H^2/2}\right)_+^2+o(1)
\end{equation}
uniformly in $m$. Both the initial error and $Dj$ become $O(1/q)$
inside the normalized square root. Uniform continuity of the square
root proves the assertion even when $v=0$.

\subsection{The normal filtration}
\begin{proof}[Proof of \eqref{eq:jet-bound}]
If $I$ is the ideal of $T$, the regular immersion gives
$I^m/I^{m+1}=\Sym^mN^\vee$. The filtration of $H^0(X,E_q)$ by
$H^0(X,E_qI^m)$ is eventually zero for each fixed $q$. Its intersection
is zero by Krull intersection at the generic point of $T$, followed
by integrality of $X$, and the vector space is finite-dimensional.
Two independent generic sections of $N(-H)$ give
$\OO(H)^2\to N$, generically invertible. Dualizing and taking
symmetric powers produces injections
\[
 \Sym^mN^\vee\hookrightarrow\OO(-mH)^{m+1}.
\]
These maps are generically injective with torsion-free source; no
identification with divided powers is used. The section filtration
therefore gives
\begin{equation}\label{eq:jet-sum}
 h^0(X,E_q)\le\sum_{m\ge0}(m+1)h^0(T,E_q|_T(-mH)).
\end{equation}
For ample $H$, divide by $q^4$ and use
\eqref{eq:uniform-profile} on its full $O(q)$ support. Its uniform
error contributes $o(1)$, since
$q^{-2}\sum_{m\le C_0q}(m+1)=O(1)$. The Riemann sum yields
\[
 v_X(E)\le\int_0^\infty
 t\left(\sqrt v-t\sqrt{H^2/2}\right)_+^2\,dt
 =\frac{v^2}{6H^2}.
\]

For nef and big $H$, choose very ample $D_0$ and $M>0$ with
$MH-D_0$ effective. For rational $0<\epsilon<1$ set
$H_\epsilon=(1-\epsilon)H+(\epsilon/M)D_0$. It is ample and
$H-H_\epsilon$ is rationally effective. Choose $a$ with $aH_\epsilon$
very ample and $a(H-H_\epsilon)$ effective. For $m=aj+t$, the
inclusions
\[
 E_q|_T(-mH)\hookrightarrow E_q|_T(-tH-jaH_\epsilon)
\]
give the same profile with $H_\epsilon^2$. First let $q$ tend to
infinity at fixed $\epsilon$, then let $\epsilon$ decrease to zero.
The original normal-jet comparison still uses $H$. This proves the
nef and big case without requiring uniform errors in $\epsilon$.

For sharpness take $T$ to be the smooth intersection of two members
of a very ample class $L$ on $X$, $H=L|_T$, and $E=\OO_X(nL)$,
$n>0$. Then $N\simeq\OO_T(H)^2$, $H^2=L^4$,
$v=n^2L^4/2$, and $v_X(E)=n^4L^4/24$. Equality follows.
\end{proof}

\subsection{The zero-volume endpoint}
A big line injected into $(E|_T)_{q_0}$ at a single Frobenius stage
forces $v_T(E|_T)>0$. Indeed further Frobenius pullback preserves the
injection, and a big line $R$ has $h^0(nR)\gg n^2$ for every large
integer $n$, including the Frobenius subsequence. Explicitly write
$aR=A_1+D_1$ with $A_1$ ample and $D_1$ effective. For $n=aj+t$,
multiplication embeds $H^0(jA_1+tR)$ into $H^0(nR)$; the finitely
many residues and ample Hilbert polynomials give the claimed bound.

If $v=0$, a nonzero positive-order jet in \eqref{eq:jet-sum} would
give $\OO(mH)\hookrightarrow E_q|_T$ for some $m\ge1$, contradicting
this observation. All positive graded pieces vanish at every stage;
the eventually zero filtration proves injectivity. The surface
$O(q)$ bound then proves the first part of \eqref{eq:jet-zero}.
For a fixed line $P$, the line $mH-P|_T$ is big for every sufficiently
large $m$, independently of $q$. Thus the jet sum for $E_q\otimes P$
has only finitely many nonzero layers, each $O(q)$ by the surface
fixed-twist estimate. Embedding an arbitrary fixed bundle in a sum
of fixed positive lines proves the remaining assertion.

\begin{corollary}\label{cor:ambient-line}
Under the normal hypotheses, if a line bundle of Iitaka dimension
at least two injects into $E_{q_0}$ on $X$, then $v_T(E|_T)>0$.
\end{corollary}
\begin{proof}
Three suitable sections of a power $R^a$ give quadratically many
independent monomials. Choose a fixed $P$ so that every $P\otimes R^t$,
$0\le t<a$, has a nonzero section. Then
$h^0(R^{p^e}\otimes P)\gg p^{2e}$ for all large $e$. Further
Frobenius pullback of the line injection contradicts
\eqref{eq:jet-zero} if the surface volume is zero.
\end{proof}

The fixed-twist endpoint gives an $O(q)$ estimate. For
$X=\PP^4$, $T=\PP^2$, $E=\OO_X$ and $P=\OO_X(1)$, the untwisted
surface volume is zero but the twisted restriction has a kernel.
The normal-generation hypothesis is also substantive: a numerical
formula for $[T]$ alone does not imply it.

\section{Primitive fourfold testers and their leading density}\label{sec:testers}
Let $X$ be a smooth projective fourfold and $H$ a very ample divisor.
Fix a generated bundle $G$ of rank $r>0$, with a presentation
$0\to B^\vee\to V\otimes\OO_X\to G\to0$. Suppose
\begin{equation}\label{eq:ambient-data}
 L=\det G\equiv\lambda H,\quad \lambda>0,\qquad
 \ch_2(G)\equiv-az,\quad a>0,
\end{equation}
where $0\ne z\in N^2(X)_\Q$ and $\deg(zHD)=0$ for every divisor $D$.
The presentation remains fixed in all the following restrictions.

\subsection{Exclusion of equality from the ambient bundle}
\begin{theorem}\label{thm:ambient-exclusion}
No fixed $(\dim V-r)$-plane in $V$ evaluates to rank at most one
everywhere in $G$. Let $j:T\to X$ be finite from a smooth integral
surface and suppose
\begin{equation}\label{eq:wedge-detection}
 U:=\im[\bigwedge^2V\to H^0(X,\bigwedge^2G)]
       \longrightarrow H^0(T,\bigwedge^2j^*G)
 \quad\text{is injective}.
\end{equation}
Put $s_T=(j^*L)^2$, $v(T)=v_T(j^*G)$ and $b(T)=v_T(j^*B)$.
For every very ample $H_T$,
\begin{equation}\label{eq:ambient-gap}
 \sqrt{2v(T)/s_T}+\sqrt{2b(T)/s_T}
 \le1-\left(1-\sqrt{1-(j^*L H_T)^{-1}}\right)^2<1.
\end{equation}
If $j_*[T]\in H\cdot N^1(X)_\R$, then $v(T)=b(T)<s_T/8$.
Condition \eqref{eq:wedge-detection} holds for all sufficiently high
smooth complete intersections of two multiples of $H$.
\end{theorem}
\begin{proof}
Suppose an ambient plane exists. Ampleness of $L$ makes the
Grassmannian map finite onto its image, so the rank-zero locus is
finite. Saturating its rank-one image gives a reflexive rank-one
subsheaf $P\subset G$: the depth lemma applies since $G/P$ is
torsion-free. On a smooth variety such a sheaf is a line bundle.
A complementary $r$-plane gives, as in
Proposition~\ref{prop:constant-geometry}, an actual sequence
\[
 0\to M^{-1}\to P\oplus\OO_X^r\to G\to0,
 \qquad P+M=L.
\]
In rational Chow,
$\ch_2(G)=(P^2-M^2)/2=L(P-L/2)$. Primitivity then gives
$\deg((P-L/2)H^2D)=0$ for every divisor $D$. Nondegeneracy of the
divisor index pairing implies $P-L/2\equiv0$, hence $\ch_2(G)\equiv0$,
contradicting $z\ne0$.

The same exclusion holds after algebraically closed field extension:
existence of a plane is a closed incidence condition in a Grassmannian,
given by its exterior square vanishing in $U$. A nonempty finite-type
scheme over algebraically closed $k$ has a $k$-point. Thus
\eqref{eq:wedge-detection} excludes the plane on $T$, and
Theorem~\ref{thm:rigidity}(i) gives \eqref{eq:ambient-gap}. The equality
of volumes in the stated numerical class follows from
$v(T)-b(T)=\deg_X\ch_2(G)j_*[T]$. For high complete intersections,
tensor their Koszul ideal resolution by $\bigwedge^2G$. Negative-twist
vanishing in degrees zero and one, by fourfold duality and Serre
vanishing, gives \eqref{eq:wedge-detection}, uniformly once both
degrees exceed a fixed bound.
\end{proof}

\subsection{Uniform convergence on a family}
\begin{lemma}\label{lem:family}
Let $\mathcal T\to S$ be a smooth projective family of integral
surfaces over a finite-type $k$-scheme, with a relatively very ample
line $H$ and a bundle $\mathcal E$ generated by a fixed number of
relative sections. On geometric fibres the functions
$q^{-2}h^0(T_{\bar s},E_{\bar s,q})$ converge uniformly, with error
$O(1/q)$, to $v_{T_{\bar s}}(E_{\bar s})$. This limiting function is
upper semicontinuous in the Zariski topology.
\end{lemma}
\begin{proof}
Relative Frobenius is finite locally free of rank $p^2$. Its direct
image of $\OO$ and the dual of that direct image are vector bundles
on the Frobenius-twisted family. Relative Serre generation and
quasi-compactness give one $m$ such that, on every geometric fibre
after the field-twist identification, there are injections
\[
 \OO(-mH)^{p^2}\hookrightarrow F_*\OO
       \hookrightarrow\OO(mH)^{p^2}.
\]
The choices of generically independent generating sections may vary
with the fibre; $m$ does not. Tensor with $E_q$ and use the projection
formula. The change caused by each of these fixed twists is $O(q)$
uniformly. To see this directly, wedges of the relative generators
embed $E$ into a fixed number of copies of $\det E$. On a smooth
member of $|H|$, the resulting line degrees for $E_q(iH)$, $|i|\le m$,
are $O(q)$ with a common constant. Their numerical degrees and
$H^2$ have finitely many values on $S$. Summing the restriction
estimates proves
\[
 |h^0(E_{pq})-p^2h^0(E_q)|\le Kq
\]
with one $K$. The geometric tail proves uniform convergence.
For fixed $q$, the Frobenius pullback of the total bundle restricts
functorially to $E_{\bar s,q}$ and is flat over $S$. Proper cohomology
semicontinuity applies. A uniform limit of real upper semicontinuous
functions is upper semicontinuous.
\end{proof}

Thus on an integral parameter space the geometric generic volume is
a lower bound for all fibres, and any strict upper bound above that
value holds on a nonempty open set. No uncountability assumption or
intersection of countably many open sets is involved.

\subsection{Generic complete intersections}
For now let $G$ be any fixed generated bundle. Choose a sufficiently
large multiple $D$ of $H$, and denote by $f_G(i,j)$ the geometric
generic volume of $G$ on intersections of members of $|iD|,|jD|$.
Bertini and the Koszul sequence give smooth integral generic surfaces
for $i,j\ge1$. Put
\[
 \gamma_D(G)=\inf_{i,j\ge1}\frac{f_G(i,j)}{ij}.
\]
\begin{lemma}\label{lem:density}
One has
\begin{equation}\label{eq:CI-limit}
 \lim_{\min(i,j)\to\infty}\frac{f_G(i,j)}{ij}=\gamma_D(G).
\end{equation}
Under \eqref{eq:ambient-data}, for sufficiently large $D$,
\begin{equation}\label{eq:density-gap}
 0\le\gamma_D(G)=\gamma_D(B)\le f_G(1,1)
 \le\frac{\deg L^2D^2}{8}
 \left[1-\left(1-\sqrt{1-\frac1{\deg LHD^2}}\right)^2\right]^2
 <\frac{\deg L^2D^2}{8}.
\end{equation}
\end{lemma}
\begin{proof}
Degenerate a divisor of degree $(i_1+i_2)D$ to the union of two
general divisors, keeping the second divisor fixed. The resulting
surface is the reduced union of two smooth surfaces, and its
structure sheaf injects into the direct sum of theirs. Flatness and
semicontinuity bound generic section dimensions by the sum at every
$q$. Choose the data over a common geometric generic parameter field,
so both component pairs have their generic dimensions simultaneously
for every $q$. Passing to volumes proves subadditivity in the first
index; the second is identical.

For fixed $u,v$, write $i=cu+i_0$ and $j=dv+j_0$ with bounded
remainders. Repeated subadditivity yields
$f_G(i,j)\le cd f_G(u,v)+O_{u,v}(i+j+1)$. Zero remainders are omitted.
Divide by $ij$ and then take the infimum over $u,v$ to prove
\eqref{eq:CI-limit}. In the primitive setting $f_G(i,j)=f_B(i,j)$.
Apply Theorem~\ref{thm:ambient-exclusion} on the $(1,1)$ surface with
$H_T=H|_T$ to obtain \eqref{eq:density-gap}.
\end{proof}
\subsection{Actual surfaces carrying the marked direction}
Choose a bundle $E=E_0(tD)$ of rank $n\ge3$, with
$\det E_0\simeq\OO_X$, and take the fixed $t$ sufficiently large.
Write $e=nt$. We require $E$ to generate first jets at every point;
this follows from Serre generation on $X\times X$ applied to the
square of the diagonal ideal. For $m\ge0$ take a general map
\begin{equation}\label{eq:det-map}
 \OO_X^{n-2}\oplus\OO_X(-mD)\longrightarrow E,
\end{equation}
and let $T_m$ be the maximal-minor locus. Let $g_G(m)$ denote the
geometric generic volume of $G|_{T_m}$.

\begin{proposition}\label{prop:det-surfaces}
After increasing the fixed starting twist, all these families have
nonempty open sets of smooth integral surfaces, with resolution
\begin{equation}\label{eq:det-resolution}
 \begin{split}
 0\to\OO(-(e+m)D)^{n-2}\oplus\OO(-(e+2m)D)
 \to E(-(e+m)D)\to I_{T_m}\to0,
 \end{split}
\end{equation}
and class
\begin{equation}\label{eq:det-class}
 [T_m]=c_2(E)+(em+m^2)D^2.
\end{equation}
They satisfy \eqref{eq:wedge-detection} for any previously fixed $G$.
For every marked rational codimension-two class $z$, $E_0$ can be
chosen so that
\begin{equation}\label{eq:marked-c2}
 c_2(E)\equiv\beta D^2-cz,\qquad c>0.
\end{equation}
The construction also works with the opposite sign of $z$.
\end{proposition}
\begin{proof}
For an $n$ by $(n-1)$ matrix, the first rank drop has codimension two
and the next has codimension six. First-jet generation allows
independent matrix entries and derivatives at each point, so a
general member avoids the deeper locus. On the rank-$(n-2)$ stratum,
failure of transversality imposes codimension three on the derivative
map $k^4\to k^2$. Together with the two value conditions this has
codimension five, greater than $\dim X$. Thus a general member is
smooth of dimension two wherever nonempty, in every characteristic.
Local elimination of an invertible minor reduces the maximal minors
to two regular equations and proves \eqref{eq:det-resolution}; on
the full-rank open the same complex is exact. Chern classes of the
complex give \eqref{eq:det-class}.

The middle bundle of the resolution is
$E_0(-((n-1)t+m)D)$. Fourfold duality and Serre vanishing give
$H^0(I_{T_m})=H^1(I_{T_m})=0$ uniformly for $m\ge0$, once $t$ is
large. Hence $H^0(\OO_{T_m})=k$, which proves nonemptiness and
connectedness; a smooth connected member is integral. Tensoring the
resolution by $\bigwedge^2G$ gives the asserted detection after a
further increase of the same fixed twist.

To realize \eqref{eq:marked-c2}, use locally free resolutions of
codimension-two structure sheaves on the smooth projective $X$.
After clearing denominators they give bundles $U,W$ with
$\det U\simeq\det W$ and
$\ch_2(U)-\ch_2(W)=cz$ in rational Chow, with $c>0$.
The determinant is trivial for a sheaf supported in codimension two,
as is also seen by its canonical trivialization off that support.
Embed $W$ as a subbundle of $\OO(aD)^M$ by dual generation, with
locally free quotient $Q$. The bundle $U\oplus Q$ has determinant
$MaD$ and second character $cz+Ma^2D^2/2$. Adjoin $\OO(-MaD)$ and
enough trivial summands to get a bundle $E_0$ of trivial determinant
and rank at least three, with second character $cz+\beta_0D^2$.
Twisting highly by $D$ preserves the marked coefficient and gives
\eqref{eq:marked-c2}. Reversing the initial class gives the other sign.
\end{proof}

\subsection{Comparison by two geometric degenerations}
\begin{theorem}\label{thm:det-density}
For every fixed generated $G$ and the above $E,D$,
\begin{equation}\label{eq:density-sandwich}
 f_G(m+e,m+e)-O_{G,E,D}(m+1)
 \le g_G(m)\le f_G(m,m)+O_{G,E,D}(m+1),\qquad m\ge1.
\end{equation}
Consequently
\begin{equation}\label{eq:det-limit}
 \lim_{m\to\infty}g_G(m)/m^2=\gamma_D(G).
\end{equation}
The left inequality also holds with the volume on any actual smooth
expected-dimensional member satisfying \eqref{eq:det-resolution}.
\end{theorem}
\begin{proof}
Choose a subbundle inclusion $G\hookrightarrow\OO_X(wD)^R$ with
$w>0$. For every fixed coherent $J$ of support dimension at most two,
the locally split inclusion remains injective after Frobenius and
tensoring with $J$. The Hilbert polynomial therefore gives
\begin{equation}\label{eq:residual-bound}
 \limsup_q q^{-2}h^0(G_q\otimes J)
 \le\frac{Rw^2}{2}\deg D^2[J]_2,
\end{equation}
where $[J]_2$ includes generic lengths. The leading coefficient is
used separately for each fixed $J$; no lower Hilbert coefficient
uniform in $m$ is needed.

The resolution makes $I_{T_m}((m+e)D)$ generated. Two general members
intersect properly, since the base scheme has codimension two. Their
complete intersection $Z$ contains $T_m$, with exact sequence
\[
 0\to J=I_{T_m}/I_Z\to\OO_Z\to\OO_{T_m}\to0.
\]
The two-dimensional cycle of $J$ is
$(m+e)^2D^2-[T_m]$, of $D$-degree $O_{E,D}(m+1)$ by
\eqref{eq:det-class}. Semicontinuity bounds the sections on the
geometric generic unrestricted complete intersection by those on
$Z$. Use this sequence and \eqref{eq:residual-bound} to obtain the
left side of \eqref{eq:density-sandwich}. The residual scheme need
not be smooth or reduced.

For the other side choose $A_0,\sigma,\tau,F_1,F_2,\eta$ at the
geometric generic point of the product of their parameter spaces:
$A_0$ consists of $n-2$ sections of $E$, $\sigma,\tau\in H^0(E)$,
$F_1,F_2\in H^0(mD)$, and $\eta\in H^0(E(mD))$.
Their determinant $D_0=\det(A_0,\sigma,\tau)$ is a nonzero section
of $eD$. Let $t$ be an independent indeterminate and vary the final
column by
\begin{equation}\label{eq:degenerating-column}
 F_1\sigma+tF_2\tau+t^2\eta.
\end{equation}
Over the field generated by the other parameters and $t$, this is
an invertible affine change of coordinates in $\eta$. Hence the
generic fibre is a field extension of the geometric generic member
of the original family. Likewise $S=(F_1=F_2=0)$ is a field extension
of the geometric generic complete intersection. These choices work
simultaneously for every Frobenius stage. Take the scheme-theoretic
closure of the generic fibre over the
discrete valuation ring at $t=0$. Its structure sheaf has no
$t$-torsion, so it is flat; call the special fibre $Z_0$.

At the generic point of $S$ the determinant $D_0$ is
nonzero. The quotient by $A_0$ has frame $\sigma,\tau$, and the two
equations become $F_1+t^2\eta_1$ and $t(F_2+t\eta_2)$. Dividing the
second by $t$ describes the closure there. The reductions $F_1,F_2$
are a regular sequence, so the divided equations are flat locally
and $S$ occurs with multiplicity one. Since $S$ is reduced and
integral, its dense-open containment gives the global
scheme-theoretic containment $S\subset Z_0$.

Flatness fixes the degree of $[Z_0]_2$ to that of \eqref{eq:det-class}.
The kernel $J$ of $\OO_{Z_0}\to\OO_S$ consequently has
two-dimensional degree $\deg D^2(c_2(E)+emD^2)=O_{E,D}(m+1)$.
Semicontinuity to $Z_0$, followed by \eqref{eq:residual-bound}, gives
the right inequality. Embedded components or nonreduced residual
pieces do not affect this argument because their generic lengths
are retained. Finally \eqref{eq:CI-limit} proves \eqref{eq:det-limit}.
\end{proof}

\subsection{An exact constant and an undetermined sign}
Return to \eqref{eq:ambient-data} and choose
$c_2(E)=\beta D^2-cz$ numerically. Put
$C_D=\deg L^2D^2$ and $s_m=\deg L^2[T_m]$. Primitivity gives the
exact identities on every actual smooth member
\begin{equation}\label{eq:primitive-constant}
 s_m=(m^2+em+\beta)C_D,\qquad
 v(T_m)-b(T_m)=ac\deg_Xz^2.
\end{equation}
For the geometric generic members,
\begin{equation}\label{eq:common-density}
 \lim_m\frac{g_G(m)}{s_m}
 =\lim_m\frac{g_B(m)}{s_m}
 =\frac{\gamma_D(G)}{C_D}<\frac18.
\end{equation}
For each fixed $\kappa$ strictly between this ratio and $1/8$, and
every sufficiently large $m$, Lemma~\ref{lem:family} gives a
nonempty Zariski open of actual smooth members with
\begin{equation}\label{eq:open-density}
 \max\{v(T_m),b(T_m)\}<\kappa s_m.
\end{equation}
More precisely their two normalized volumes can simultaneously be
made arbitrarily close to the common limit on a suitable nonempty
open for each sufficiently large $m$. The left bound in
\eqref{eq:density-sandwich} gives the corresponding asymptotic lower
bound for every smooth member. These opens have $k$-points even when
$k$ is the algebraic closure of a finite field.

Reversing the marking in \eqref{eq:marked-c2} gives the same leading
density and reverses the constant in \eqref{eq:primitive-constant}.
The leading limits, and even the fixed relative gap below $1/8$, do
not determine its sign. The comparison error in
\eqref{eq:density-sandwich} is of order $m$, while the marked
contribution is constant.

There is a useful exact sufficient test on any actual calibration
$\ch_2(U)=-az$, $[T]=HD_1-cz$, with $a,c>0$ and $U$ generated:
\begin{equation}\label{eq:sign-test}
 ac\deg z^2=v_T(U|_T)-b_T(U|_T)
 \ge v_T(U|_T)-\tfrac12\cJ_T(U|_T).
\end{equation}
An independently proved upper bound $\cJ_T(U|_T)\le2v_T(U|_T)$
therefore certifies this one sign. If the actual normal bundle meets
Theorem~\ref{thm:jets}, the lower certificate for $v_T(U|_T)$ can be
replaced by $\sqrt{6H_T^2v_X(U)}$. No such required upper bound for
all primitive calibrations is supplied here.

\subsection{Actual normal directions and finite-cover certificates}
The normal hypothesis used in Theorem~\ref{thm:jets} can be checked
on the preceding determinantal surfaces without appealing to their
numerical cycle classes.

\begin{proposition}[Positive normal directions on actual rank drops]\label{prop:tester-normal}
Let $T$ be a smooth transverse first rank-drop surface of a bundle
map $S\to E$ of ranks $n-1,n$ on a smooth fourfold, with no deeper
rank drop on $T$. Write $K$ and $Q$ for the kernel line and rank-two
cokernel of the map restricted to $T$. Suppose $S^\vee$ is generated
and there exists an ample line $H_X$ such that $E(-H_X)$ is generated.
Then
\begin{equation}\label{eq:tester-normal}
 N_{T/X}\simeq K^\vee\otimes Q,\qquad
 H=H_X|_T+c_1(K^\vee)\ \text{is ample},\qquad
 N_{T/X}(-H)\ \text{is generated}.
\end{equation}
In particular these hypotheses hold for the high-twist families
of Proposition~\ref{prop:det-surfaces} after a further fixed
increase of the starting twist.
\end{proposition}
\begin{proof}
Eliminate an invertible $(n-2)$-minor at a point of $T$. The remaining
two entries are local regular equations. Their linearization
identifies the normal map with the resulting map into
$\operatorname{Hom}(K,Q)$; transversality makes it an isomorphism.
The local descriptions agree under changes of frames, so this
gives the displayed bundle isomorphism. Since $K^\vee$ is a quotient
of $S^\vee|_T$, it is generated and nef. Similarly $Q(-H_X|_T)$ is
a quotient of $E(-H_X)|_T$, so it is generated. Tensoring with the
negative of $H$ gives precisely this latter bundle.
In \eqref{eq:det-map} the dual of the source is the sum of trivial
lines and $\OO_X(mD)$, hence generated for all $m\ge0$; a sufficiently
large fixed twist of $E_0$ makes $E(-H_X)$ generated. This proves the
assertion for every smooth member satisfying the stated transversality.
\end{proof}

\begin{corollary}[Volume certificates on one fixed tester]\label{cor:tester-certificate}
In the actual calibration of \eqref{eq:sign-test}, put $A=U|_T$
and choose a generating presentation of $U$ on $X$ with dual kernel
$B_X$. If $T$ and a nef and big line $H$ satisfy the normal hypothesis
of Theorem~\ref{thm:jets}, then
\begin{equation}\label{eq:tester-ambient-certificates}
 \begin{split}
 b_T(A)&\ge\sqrt{6H^2v_X(B_X)},\\
 b_T(A)=0&\ \Longrightarrow\ 
 h^0(X,(B_X)_q\otimes P)=O(q)\quad\text{for every fixed bundle }P,\\
 ac\deg_Xz^2&\ge\sqrt{6H^2v_X(U)}-\tfrac12\cJ_T(A).
 \end{split}
\end{equation}
Independently, let $\pi:T'\to T$ be a proper dominant generically
finite map from a smooth surface of degree $f$, and suppose that
at a fixed power $q_0$ there is a sheaf injection
$\bigoplus_i L_i\hookrightarrow(\pi^*A)_{q_0}$ with each $L_i$ ample.
Then
\begin{equation}\label{eq:tester-line-certificate}
 2v_T(A)\ge\frac{\sum_i L_i^2}{f q_0^2}.
\end{equation}
A cost upper bound no larger than the right side of
\eqref{eq:tester-line-certificate} therefore also implies
$\deg_Xz^2\ge0$ for this calibration.
\end{corollary}
\begin{proof}
The exact presentation restricts to $T$, so
$b_T(A)=v_T(B_X|_T)$. Apply the normal-jet theorem to $B_X$ and to
$U$, including its zero-volume endpoint, and use
\eqref{eq:sign-test}. For the second assertion, flatness of
Frobenius on $T'$ preserves the injection at every subsequent
power. Apply the ample Hilbert polynomials to the left summands and
Proposition~\ref{prop:growth} to the right, using its degree scaling
and the factor $q_0^2$. This gives \eqref{eq:tester-line-certificate}.
The sign implication follows again from \eqref{eq:sign-test}.
The map used for this lower-volume estimate need not belong to
the finite covers used in the definition of the cost.
\end{proof}

These certificates constrain the ambient complementary bundle as
well as the actual restriction. They require the same calibrated
objects, not a replacement by a numerically equivalent surface or
bundle. No universal cost upper bound meeting either certificate
has been established here.

\section{Relation to prior work}\label{sec:comparisons}
\subsection{Established invariants and inputs}
The invariant $\lim_q q^{-d}h^i(F^{e*}E)$ is explicitly proposed as
cohomological Frobenius volume by Brenner
\cite[Remark 2.12]{BrennerIrrational}. Strong HN slope formulas for
Hilbert--Kunz multiplicities are developed by Brenner
\cite[Theorem 3.6]{BrennerRational} and Trivedi
\cite[Theorems 4.12 and 4.14]{TrivediCurves}. In those graded
dimension-two results the associated projective variety is a curve;
the multiplicity involves a sum over twists. Trivedi's sharp bound
already has an equality criterion in terms of strong semistability.
These curve results provide established sharp bounds and equality
criteria expressed through slope moments.

Trivedi's density theorem \cite[Theorem 1.1]{TrivediDensity} supplies
uniformly convergent normalized graded functions whose integral
recovers Hilbert--Kunz multiplicity. Dao--Smirnov
\cite[Corollary 3.10]{DaoSmirnov} prove convergence results for sums
of twisted intermediate cohomology under their stated depth
hypotheses. Here the quantities are the two fixed-bundle coefficients
$q^{-2}h^0(A_q)$ and $q^{-2}h^0(B_q)$, and the cokernel of their
specified curve restriction. Their precise convergence and error
statements are proved here directly.

Langer's finite strong HN stabilization
\cite[Theorem 2.7]{Langer} is the external input in
Section~\ref{sec:ruled}. Our general surface inequality and its
constant-subspace rigidity do not assume semistability. Evaluation
kernels and their dual spans are classical objects; Butler's work
\cite{Butler} is an important curve antecedent. The evaluation
sequences used for sharpness are classical constructions, and the
negative pencil at equality is the corresponding complete
$\PP^1$ evaluation block.

\subsection{Section bounds, equality structures, and normal directions}
Yuan--Zhang \cite[Theorem 1.1]{YuanZhang} give effective upper bounds
for sections of line bundles in arbitrary characteristic. Their
Clifford-type refinement in Theorem 1.2 has additional characteristic
zero and canonical-class hypotheses. The normal-jet theorem here
concerns an arbitrary vector bundle in positive characteristic and
couples its fourfold and surface Frobenius volumes under a specified
normal-bundle condition. The conormal filtration and the use of
symmetric powers are classical; the rank-independent profile,
coefficient $6$, and the zero-volume endpoint are proved in
Section~\ref{sec:jets}.

Sun \cite[Theorem 5.2]{Sun} obtains Chern-character inequalities from
Frobenius semipositivity and slope estimates. Raha
\cite[Theorems 1.2 and 1.4]{Raha} proves section bounds on the smooth
quadric and identifies actual bundle structures at equality under
semistability assumptions. These results are relevant predecessors
for section bounds with geometric equality. The pair of fixed
Frobenius volumes, its all-cover restriction cost, and the
constant-subspace condition in Theorems~\ref{thm:main} and
\ref{thm:rigidity} specify the distinct question addressed here.

Coskun--Huizenga \cite[Theorem 5.2]{CoskunHuizenga} study generation
and cohomology for general bundles with prescribed characters on
Hirzebruch surfaces. Section~\ref{sec:ruled} fixes an arbitrary actual
generated bundle on $\PP^1$ times an arbitrary smooth curve. Its
affine restriction coefficient retains the eventual zero-slope
section constant and distinguishes the two optimization procedures.
Theorem~\ref{thm:sameK} further distinguishes actual representatives
having identical integral $K_0$ data.

Hartshorne's high-self-intersection theorem
\cite[Theorem 4.1]{HartshorneCurves}, together with relative
Frobenius and surface resolution, is the classical geometric input
to the positive-section obstruction. The cost statement in
Section~\ref{sec:curve-sources} additionally requires the actual
curve-source presentation and its exact restriction law on every
finite cover.

Fernandez-Caballero \cite{Fernandez} studies convergence and
periodicity for powers of line bundles and their twists by fixed
coherent sheaves. Here the varying bundle is $F^{e*}A$, rather than
a power of a fixed line bundle.

The numerical primitive intersection problem on fourfolds is also
related to the uniruled case in \cite{LiuLiuInertia}. Their negative
inertia comparison concerns numerical intersections after birational
and generically finite maps; the present curve-source estimate on
non-uniruled surfaces concerns actual restrictions of bundles.
In \cite{LiuLiuSymplectic}, prescribed Chow classes and their pairing
are realized by actual symplectic bundles and divisors on a common
surface. The restriction cost considered here instead depends on
the chosen generated representatives and does not descend to integral
$K_0$, as Theorem~\ref{thm:sameK} shows. Neither construction is an
input to the proofs of the paired inequalities or the cost computations.

Chen \cite[Corollary 9.1]{Chen} states a positivity result for primitive
codimension-two numerical classes in positive characteristic. The
arguments here use no such general assertion. In particular the
constant term in \eqref{eq:primitive-constant} is not determined by
the common leading density.

\subsection{Orders of limits and primitive intersections}
For clarity the quantities in the paper have different quantifiers.
In $\delta(A,C)$, $A$ and $C$ are fixed before $q\to\infty$. In
$\cJ_T(A)$, every finite cover and curve is fixed before that limit,
and only afterwards is the infimum taken over all pairs. In
\eqref{eq:graph-cost}, the class of covers is restricted to base
Frobenius and the class of curves to graphs; the outer limit is
$Q\to\infty$. In \eqref{eq:large-curve-energy} there is no cover,
and the outer constraint is $C^2\to\infty$. Finally,
\eqref{eq:det-limit} first takes the Frobenius volume of a geometric
generic surface at each fixed $m$, and then lets $m$ grow. No proof
requires errors uniform over all covers and all curves at once.

The core theorem provides a sharp constraint on the two nonnegative
numbers $v$ and $b$. It allows either sign of $v-b$. On the calibrated
fourfold testers that difference is the exact marked intersection in
\eqref{eq:primitive-constant}. The common leading density and strict
relative volume gap leave its constant term undetermined. The
explicitly sufficient inequality in \eqref{eq:sign-test} remains
additional geometric information, and the same-$K_0$ example explains
why it cannot be inferred from the characteristic data of a chosen
representative alone.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\end{document}